\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools}
\usepackage[margin=1.13in]{geometry}
\usepackage{microtype}
\usepackage[hidelinks,pdftitle={Convex polygons, cups and caps up to a polynomial factor},pdfauthor={Mack Grenfell, Wilhelm Klopp, Dave Askey}]{hyperref}
\allowdisplaybreaks
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\eps}{\epsilon}
\newcommand{\HH}{\mathcal H}
\newcommand{\LL}{\mathcal L}
\newcommand{\G}{\mathcal G}
\newcommand{\DD}{\mathcal D}
\newcommand{\Om}{\Omega}
\newcommand{\TO}{\widetilde\Omega}
\newcommand{\EE}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\ind}{\mathbf 1}
\newcommand{\dn}{\operatorname{dens}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\wt}{\operatorname{wt}}
\newcommand{\norm}[1]{\lVert#1\rVert_\infty}
\newcommand{\cA}{\mathcal A}
\newcommand{\cB}{\mathcal B}
\newcommand{\cR}{\mathcal R}
\newcommand{\cN}{\mathcal N}
\newcommand{\HSSauthors}{Hu--Shao--Shen}
\newcommand{\lefts}{\mathsf L}
\newcommand{\rights}{\mathsf R}
\title{Convex polygons, cups and caps up to a polynomial factor}
\author{Mack Grenfell}
\author{Wilhelm Klopp}
\author{Dave Askey}
\date{26 December 2026}
\begin{document}
\begin{abstract}
Let $3\le a,u\le n\le a+u-2$, and let $N(n,a,u)$ be the largest number of
points in the plane, no three on a line and with distinct $x$-coordinates,
with no $n$ points in convex position, no cap with $a$ points and no cup with
$u$ points. Erd\H{o}s, Tuza and Valtr conjectured in 1996 that
$N(n,a,u)=\sum_{i=n-u}^{a-2}\binom{n-2}{i}$. We prove that for every
$\eps>0$ this is true up to a factor $n^{O_\eps(1)}$ if $a,u\ge\eps n$.
The main step is the following bound. Let $P$ be a nonempty finite set of points in
general position with distinct $x$-coordinates that has at most $h\ge1$ points in
convex position and at most $ph$ edges in a cap, where $\eps\le p\le1/2$. Then
$\log_2|P|\le H(p)h+O_\eps(\log(h+2))$, where $H$ is the binary entropy function.
For $p=1/2$ the condition on the
caps can be dropped. The bound is then the recent theorem of Hu, Shao and Shen
that $\mathrm{ES}(n)\le2^{n+O(\log n)}$, and our proof is a weighted version of
theirs. It works for generalized configurations. So the bound
$2^{n+O(\log n)}$ also holds for generalized configurations and, by a theorem
of Dobbins, Holmsen and Hubard, for families of pairwise non-crossing convex
bodies in general position. The proof was found and written by AI systems and
has not been checked by a person.
\end{abstract}
\maketitle

\section{Introduction}

All sets of points and all configurations in this paper are finite, and $n\ge3$
is an integer. A set of points in the plane is in general position if no three of them are
on a line, and in convex position if every point is a vertex of the convex
hull. Let $\mathrm{ES}(n)$ be the smallest number such that every set of
$\mathrm{ES}(n)$ points in general position contains $n$ points in convex
position. Erd\H{o}s and Szekeres \cite{ES35,ES60} conjectured that
$\mathrm{ES}(n)=2^{n-2}+1$ and proved
$2^{n-2}+1\le\mathrm{ES}(n)\le\binom{2n-4}{n-2}+1$. Suk \cite{Suk} proved
$\mathrm{ES}(n)\le2^{n+o(n)}$. After improvements of the error term in
\cite{HMPT,HSS1}, Hu, Shao and Shen \cite{HSS} proved in a preprint of December 2026 that
\begin{equation}\label{eq:hss}
 \mathrm{ES}(n)\le2^{n+O(\log n)} .
\end{equation}

The classical upper bound comes from cups and caps. Choose coordinates in
which the points have distinct $x$-coordinates. A \emph{cap} is a set of
points whose consecutive slopes decrease from left to right, a \emph{cup}
one whose consecutive slopes increase. By \cite{ES35} a set with no cap of
$a$ points and no cup of $u$ points has at most $\binom{a+u-4}{a-2}$ points,
and this is sharp. Erd\H{o}s, Tuza and Valtr \cite{ETV} studied all three
conditions together. Let $N(n,a,u)$ be the largest size of a set of points
in general position and with distinct $x$-coordinates that contains no $n$
points in convex position, no cap of $a$ points and no cup of $u$ points.
They conjectured that
\begin{equation}\label{eq:etvconj}
 N(n,a,u)=\sum_{i=n-u}^{a-2}\binom{n-2}{i}\qquad
 \text{for }a,u\le n\le a+u-2,
\end{equation}
proved that the right-hand side is a lower bound, and proved that
the conjecture for all $a$ and $u$ is equivalent to its case $a=u=n$, which is the
Erd\H{o}s--Szekeres conjecture. Baek \cite{Baek} proved \eqref{eq:etvconj} for $a=4$ and $u=n$. The other cases with $a=4$ follow from the bound for cups and caps.
Baek and Balko \cite{BB} proved a version with split polygons.

\begin{theorem}\label{th:etv}
For every $\eps>0$ there is a constant $C$ such that for all $n\ge3$ and
all integers $a,u$ with $\eps n\le a,u\le n\le a+u-2$ and $a,u\ge3$,
\[
 \sum_{i=n-u}^{a-2}\binom{n-2}{i}\ \le\ N(n,a,u)\ \le\
 n^{C}\sum_{i=n-u}^{a-2}\binom{n-2}{i}.
\]
\end{theorem}

The bound \eqref{eq:hss} alone gives only $N(n,a,u)\le2^{n+O(\log n)}$. If
$a=pn$ with a fixed $p<1/2$, the sum in Theorem \ref{th:etv} is
$2^{(H(p)+o(1))n}$, which is exponentially smaller. The equivalence proved
in \cite{ETV} does not help here either. It adds suitable point sets to a set
that violates \eqref{eq:etvconj} and obtains a set that violates the
Erd\H{o}s--Szekeres conjecture. The sizes are added, so a violation by a
large factor for small $a$ can disappear in the error term of \eqref{eq:hss}.

Theorem \ref{th:etv} follows from a bound for sets with short caps. We state
it for generalized configurations. These are finite sets of points in which
the lines through pairs of points are replaced by pseudolines \cite{GP81,GP84}.
They are described by simple allowable sequences or, for at least three points,
equivalently by uniform acyclic oriented matroids of rank three. One half-period of
the sequence is enough. It starts with a linear order of the points and exchanges
neighbours until every pair has been exchanged once. We call it a simple allowable
half-period. Section \ref{sec:geometry} contains the definitions that we need. All
subsets of a configuration with one or two points are convexly independent. Every set of points in general position is a
generalized configuration. Caps and cups are defined with respect to the initial
order of the half-period, just as they depend on the choice of the
$x$-axis for points. One configuration can have several such descriptions, and the
following theorem holds for each of them.

\begin{theorem}\label{th:main}
For every $0<\eps\le1/2$ there is a constant $C_\eps$ with the following
property. Let $\eps\le p\le1/2$ and let $P$ be a nonempty generalized
configuration, given by a simple allowable half-period, in which every convexly independent subset has at most $h$
elements and every cap has at most $ph$ edges, where $h\ge1$. Then
\begin{equation}\label{eq:main}
 \log_2 |P|\le H(p)\,h+C_\eps\log_2(h+2),
 \qquad H(p)=-p\log_2p-(1-p)\log_2(1-p) .
\end{equation}
For $p=1/2$ the condition on the caps can be omitted. Caps and cups can
be exchanged.
\end{theorem}

The theorem is sharp up to the term $O_\eps(\log h)$ (Corollary
\ref{cor:sharp}). We do not know whether $C_\eps$ can be chosen
independently of $\eps$. We did not try to make $C_\eps$ small. With the
parameters as chosen in the proof it is larger than $2^{10^{97}}$ for every $\eps$, so the theorem is
an asymptotic statement and says nothing about sets of any practical size. For $p=1/2$ and points in the plane, Theorem
\ref{th:main} is the main theorem of \cite{HSS}.

\begin{corollary}\label{cor:general}
Let $g(n)$ be the smallest number such that every generalized configuration
of $g(n)$ points contains $n$ convexly independent points, and let
$b(n)$ be the smallest number such that every family of $b(n)$ pairwise
non-crossing convex bodies in the plane in general position contains $n$
bodies in convex position. Then $b(n)=g(n)\le2^{n+O(\log n)}$.
\end{corollary}

Here a convex body is a nonempty compact convex set, as in \cite{DHH}. A family of convex bodies is in convex position if no body is contained
in the convex hull of the union of the others, and in general position if
every three bodies are in convex position. Two bodies $A$ and $B$ are
non-crossing if $A\setminus B$ and $B\setminus A$ are simply connected. In
particular, disjoint bodies are non-crossing. The equality $b(n)=g(n)$ is a
theorem of Dobbins, Holmsen and Hubard \cite{DHH}. As far as we know, the best bound
before was $2^{n+O(\sqrt{n\log n})}$, by Holmsen, Mojarrad, Pach and Tardos
\cite{HMPT}.

\subsection*{The method, and what is new}
The method is that of Hu, Shao and Shen \cite{HSS}. The two sweeps, the
selection of steps by a parity argument, the grouping of copies, the walks on
matched lists, the complementary bounds, the alternating marks, the perturbation of words, the cuts
and the iteration are all theirs. Where a lemma corresponds to a part of \cite{HSS}, we name that part, and
many of these proofs keep the structure of the proof there. Two things are new.

First, we use only the order of the slopes, not their values. A few steps in
\cite{HSS} use coordinates, for example that the slope of a chord is a weighted
average. They can be replaced by arguments about the order.
This gives the result for generalized configurations.

Second, we count with weights. In \cite{HSS} each point of $P$ is encoded by a
word in two letters, one for caps and one for cups. Words are counted
uniformly, and the proof shows that words of length close to $h$ are enough. We give the two letters the probabilities $p$
and $1-p$, so that a word with $ph$ cap letters among $h$ letters has
probability $2^{-H(p)h}$. When a cap with $i$ edges and a cup with $j$ edges
are joined to a convex polygon, we use the weight $(1-p)i+pj$ in place of
the number of vertices $i+j$. It turns out that the two choices fit
together: a word with $h+s$ letters and a probability of at most $2^{-H(p)h}$
has a weight that exceeds the weight $2p(1-p)h$ of a cap with $ph$ edges and a
cup with $(1-p)h$ edges by at least a constant times $s$ (Lemma \ref{lem:margin}).

Because the weights enter almost every estimate, we give a complete proof of
Theorem \ref{th:main} and do not refer to \cite{HSS} for any step. We also
include a short proof of the lower bound in Theorem \ref{th:etv}, which is due to
\cite{ETV}. We use \cite{DHH} for the equality in Corollary \ref{cor:general}. The reader who knows \cite{HSS} can
follow the same order of sections.

\section{Notation and an entropy inequality}\label{sec:margin}
All logarithms are binary unless written $\ln$. Fix $0<\eps\le p\le 1/2$ and put
\begin{equation}\label{eq:cost}
 q=1-p,\quad \lambda=-\log p,\quad \mu=-\log q,\quad
 R_0=\lambda-\mu,\quad H_2(p)=p\lambda+q\mu .
\end{equation}
We count the edges of a chain, even when a threshold is stated in vertices.

In Theorem \ref{th:main} we can replace $h$ by $\max(2,\lceil h\rceil)$, at a
cost of at most one in the leading term and in the logarithm. So we assume that
$h\ge2$ is an integer. We write $H_2$ for the entropy function, because $H$ is
used for $h+2$ below.

From here to the end of Section \ref{sec:iteration} we keep the hypotheses of
Theorem \ref{th:main}. So $P$ is nonempty and given by a fixed simple allowable
half-period, its convexly independent subsets have at most $h$ elements,
and its caps have at most $ph$ edges if $p<1/2$. For $p=1/2$ caps are
arbitrary.

Here is the reason for two different uses of $p$. In a binary word
an east step records a cap increment and a north step a cup increment.
Give east and north probabilities
$p,q$ independently. For a word $V$ of length $h+s$ with $a$ east steps,
\begin{equation}\label{eq:prob}
 \PP(V)=2^{-B-\mu s+R_0(ph-a)},\qquad B=hH_2(p).
\end{equation}
For the geometry use the linear form $qi+pj$ on a cap and a cup of
lengths $i,j$, respectively. Its value at $(ph,qh)$ is $C_0=2pqh$.
Let $f_1,f_2$ be the numbers of east and north steps among the first $u$
steps of $V$. The height relevant to this form is
\begin{equation}\label{eq:J}
 J_V(u)=2(q f_1-p f_2)=2(f_1-pu).
\end{equation}
It has mean zero in the word measure. The following strict gain will
separate the two sides of a geometric join.

\begin{lemma}\label{lem:margin}
There are $0<\delta<1/10$ and $\gamma>0$ depending only on $\eps$
such that for $s>0$ and $a+c=h+s$,
\begin{equation}\label{eq:margin}
 R_0(ph-a)\le(\mu+2\delta)s
 \quad\Longrightarrow\quad qa+pc\ge C_0+\gamma s .
\end{equation}
\end{lemma}
\begin{proof}
For $p<1/2$ the excess $qa+pc-C_0$ is $ps-(q-p)(ph-a)$. Its ratio to $s$ is
at least $p-(q-p)(\mu+2\delta)/R_0$ under the stated condition.
At $\delta=0$ this lower bound is $(p\lambda-q\mu)/R_0$.
The numerator vanishes at $0$ by continuity and at $1/2$, and has
second derivative $(1/q-1/p)/\ln 2<0$ between them.
Also $(q-p)/R_0\to(\ln 2)/2$ at $1/2$, giving the positive
limit $(1-\ln 2)/2$ for the lower bound. So $(q-p)/R_0$ and this bound extend
continuously to $[\eps,1/2]$, and the bound is positive there. By compactness
we can fix a positive $\delta$ and then $\gamma\le1/2$ for all $p<1/2$. At $p=1/2$ itself the excess is exactly $s/2$.
\end{proof}

Section \ref{sec:reduction} starts with a guide to the rest of the proof.

\section{Formal slopes and rank paths}\label{sec:geometry}
A simple allowable half-period starts at a linear order $\prec$ on $P$,
makes adjacent transpositions, and interchanges each pair once. It ends
in reverse order. Attach distinct real numbers $\theta_{ab}=\theta_{ba}$,
called slopes, to the swaps, decreasing in the order in which the swaps
occur. A swap is also called an event, and at it the two elements
are tied. Earlier positions in a permutation are called higher. Choose one
value of $\theta$ between any two successive events of $P$ and one beyond them
at either end. These finitely many values are called cuts, and at a cut nothing is
tied. If there is no event, there is one cut. Restrictions keep the same slopes
and cuts, also if several cuts then lie between two successive events of the
restriction. For $a\prec b\prec c$ restriction to the triple gives
exactly the alternatives
\begin{equation}\label{eq:bet}
 \theta_{ab}<\theta_{ac}<\theta_{bc}\quad(+),\qquad
 \theta_{ab}>\theta_{ac}>\theta_{bc}\quad(-).
\end{equation}
Write $[a,b,c]$ for this sign and extend by alternation. For $a\prec b$,
$w$ is above the tie $ab$ exactly when $[a,b,w]=+$. For $w$ to the left,
between, or to the right the respective tests are $\theta_{wa}<\theta_{ab}$,
$\theta_{aw}>\theta_{ab}$, or $\theta_{bw}>\theta_{ab}$, by the pair orders.

We use the usual circuit description of convex independence. On four
distinct labels in any order the signs, up to a common factor, are
\begin{equation}\label{eq:circuit}
 ([b,c,d],-[a,c,d],[a,b,d],-[a,b,c]).
\end{equation}
Each sign belongs to the label that its bracket omits. A restriction is
convexly independent when none of its quadruples has a singleton sign, that
is, one sign different from the other three. For a planar realization these are the signs
of the coefficients in the affine dependence, by expansion in minors.
A point in the hull of the others belongs to a triangle of others, since
a convex combination with minimal support has affinely independent
support (otherwise vary its coefficients along a dependence until one
vanishes). General position rules out smaller support. This gives the
usual definition. With distinct abscissas, order the values
$\eta-\theta\xi$ at a point $(\xi,\eta)$ from largest to smallest as
$\theta$ decreases. The swaps occur at the ordinary slopes. Swaps
at the same slope are disjoint. Put them in any order and give all swaps
distinct formal slopes in the resulting order. This preserves every triple,
because its three ordinary slopes are distinct. A generic
choice of axis gives distinct abscissas. Negating all formal slopes
preserves the initial order if we reverse the sequence and reverse each
permutation. It interchanges the two types of chains and preserves
\eqref{eq:circuit} up to sign.

\begin{lemma}[Exposed elements of a half-period]\label{lem:exposed}
An element of a restriction is never a singleton sign in a circuit
of that restriction if and only if it appears first or last at some
strict cut of its restricted half-period.
\end{lemma}
\begin{proof}
First, both signs occur in \eqref{eq:circuit}. A permutation of the
four labels merely permutes the corresponding signs up to a common
factor, so take $a\prec b\prec c\prec d$. Equal circuit signs would
force $[a,b,c],[a,b,d],[a,c,d]$ to alternate, which is impossible
by comparing $\theta_{ab},\theta_{ac},\theta_{ad}$ using \eqref{eq:bet}.

Fix the element $e$. Orient the pairs of other points by $i\to j$
when $[e,i,j]=+$. A directed triangle is equivalent to three equal
signs at the other points of \eqref{eq:circuit} with $a=e$, hence
to a singleton at $e$. Order the others by increasing $\theta_{ei}$
and color them by their side of $e$ in $\prec$. By \eqref{eq:bet}
arrows run forward within a color and backward between colors.
Three points in slope order with colors alternating form a directed
triangle. If there are no such three, the colors form at most two
blocks, and the arrows are transitive, ordering the blocks in reverse
sequence and preserving their internal orders. These blocks are
separated by a slope cut exactly when $e$ can appear first or last.
Indeed at threshold $\theta$ it is first if the left slopes exceed
$\theta$ and the right ones are smaller, and last for the reversed
inequalities. This also covers an empty color class.
\end{proof}

\begin{lemma}[Order for abstract order types]\label{lem:order}
The same model is available for any uniform acyclic rank-three
oriented matroid, preserving its triple signs.
\end{lemma}
\begin{proof}
For clarity we give the argument using the defining sign axioms.
Circuits have signs \eqref{eq:circuit}, both signs occur by acyclicity,
and we use circuit elimination and the three-term chirotope sign axiom.
Let $\operatorname{cl}(S)$ add to $S$ each singleton positive of a
circuit with all negatives in $S$. The circuit is a witness for this label over $S$. The operation is
monotone and idempotent. Indeed, let a label $x$ outside
$\operatorname{cl}(S)$ have a witness over $\operatorname{cl}(S)$. Eliminate
a negative outside $S$ against its own witness over $S$. Elimination gives
a circuit whose signs come from the two old ones with the eliminated label
absent. Only $x$ can be positive there, and it is, since both signs occur.
Each elimination reduces the number of negatives outside $S$. In the end
$x$ has a witness over $S$, a contradiction. For closed
$S$ and distinct $x,y$ outside it, $x\in\operatorname{cl}(S\cup\{y\})$
and $y\in\operatorname{cl}(S\cup\{x\})$ are incompatible. Eliminating
$y$ would give a witness for $x$ over $S$. In both applications the
circuits cannot be opposites since each has three negatives. A maximal
proper closed set therefore misses a single element $e$. Indeed the
empty set is closed, and if a maximal proper closed set missed two
elements, adjoining either and taking closure would give the whole
ground set, contrary to the incompatibility just proved. In particular
$e$ is never the singleton in \eqref{eq:circuit}.

Put $e$ first and order the others by $i\prec j$ when $[e,i,j]=+$.
A directed triangle would make the last three signs in \eqref{eq:circuit}
with $a=e$ equal, which is impossible. Thus this is a linear order.
For $a\prec b\prec c\prec d$ the sequence
\begin{equation}\label{eq:packet}
 [a,b,c],\ [a,b,d],\ [a,c,d],\ [b,c,d]
\end{equation}
changes sign at most once. If $a=e$ this follows at once. Otherwise
take any three entries. They have a common label $k$, and they belong to
the pairs $ij,il,jl$ in this order, where $i\prec j\prec l$ are the other
three labels. With $s_i=[k,e,i]$ and likewise for $j,l$, the sign
axiom says that
$s_i[k,j,l],-s_j[k,i,l],s_l[k,i,j]$ are not all equal. Multiply by
$s_i s_j s_l$. Since $s_i=+$ exactly for $i\prec k$, the sign
$s_i s_j[k,i,j]$ equals the sign on that triple in increasing order.
So the products are the entries for $jl,il,ij$ with the middle one
negated, and the three entries do not alternate.

To realize such a sign system, remove its first element $a$ and use
induction, starting with at most two labels. Stably sort the remaining
swaps $bc$, $b\prec c$, putting those with $[a,b,c]=+$ first.
For $b\prec c\prec d$ the old order is $cd,bd,bc$ when $[b,c,d]=+$
and $bc,bd,cd$ otherwise. In either order \eqref{eq:packet} puts
the positive class first, since its first three signs are read backwards in the
former case and forwards in the latter. Hence this sorting commutes only disjoint
swaps, which preserves adjacency. At the division between classes
move $a$ from first to last by adjacent swaps. It encounters $c$ before
$b$ for a positive pair, after their interchange, and $b$ before $c$
for a negative pair, before their interchange. This gives exactly
\eqref{eq:bet} with the prescribed signs.
\end{proof}

A chain is an increasing list in $\prec$. A cap has strictly decreasing
successive slopes, a cup strictly increasing ones. Lengths zero and one
qualify for either. For nonempty $X\subseteq P$ write $A(X),U(X)$ for
the maximum cap and cup lengths, $S(X)=A(X)+U(X)$ and $E(X)=S(X)-h$.

\begin{lemma}[Formal-slope version of \HSSauthors, \S2]\label{lem:join}
A chain of either type is convexly independent. For a cap and a cup
with the same two distinct endpoints and respective lengths $i,j$,
the union is convexly independent of size $i+j$. Consequently
\begin{equation}\label{eq:join}
 A(X),U(X)\le h-1,\quad qi+pj\le C_0,\qquad
 qA(X)+pU(X)\le C_0+p E(X).
\end{equation}
\end{lemma}
\begin{proof}
A chord slope lies between the extreme slopes of its constituent edges,
by splitting off the final edge and applying \eqref{eq:bet} inductively.
Thus all triples of a cap in increasing order are negative and all
triples of a cup positive. Each cap edge has the other cap vertices
below its tie, and the interior vertices are above the endpoint tie.
The statements reverse for cups. The interiors are disjoint. At the
endpoint tie every inner cup point lies below the two endpoints.
At higher slopes the left endpoint stays above it, and at lower slopes
the right endpoint does so, since each pair interchanges only once.
Thus the top two tied at a cap edge support the entire union from above.
Likewise an inner cap point stays above the right endpoint at higher
slopes and above the left one at lower slopes, so each cup edge
supports the union from below.

Each endpoint of a supporting edge is first or last immediately
on one side of its tie in the restriction.
Lemma \ref{lem:exposed} proves independence. The size is
$(i+1)+(j+1)-2=i+j$, also for two single edges.
For a lone nonsingleton chain use its chord for the other chain.
A singleton is independent directly. Finally
$qi+pj=p(i+j)+(q-p)i$, with $i+j\le h$ and $i\le ph$ when $q>p$.
The same computation with $A+U=h+E$ proves the last inequality.
\end{proof}

For a word $V$ of east and north steps set $H_V=f_1-f_2$, its raw
height, so $H_V(u)=J_V(u)+(2p-1)u$ through its length.
Extend both heights constantly beyond the end. Use integer times and
supremum distance. In comparing words of unequal lengths we always
use raw heights. At equal length the two distances coincide.
If two traversals with pauses on a common clock differ by at most $d$
in each coordinate, then
\begin{equation}\label{eq:paths}
 \norm{H_V-H_{V'}}\le 2d.
\end{equation}
Indeed, for any time of the longer word take a clock slot where this word
has reached it. If the coordinate differences are $i,j$ there, the times
differ by $|i+j|$ and the heights by $|i-j|$. Raw heights are
$1$-Lipschitz, also beyond the end, so moving the other word to the same
time gives at most $|i-j|+|i+j|=2\max(|i|,|j|)$.

For $a\in X$ define four ranks at threshold $\theta$ by maximizing lengths,
with length zero always admissible. The edge indicated below is incident
with $a$.
\begin{equation}\label{eq:ranks}
\begin{array}{c|cc}
 &\text{ending at }a&\text{starting at }a\\ \hline
 \text{cap}&x\quad(\text{last}\ge\theta)&w\quad(\text{first}\le\theta)\\
 \text{cup}&z\quad(\text{last}\le\theta)&v\quad(\text{first}\ge\theta)
\end{array}
\end{equation}
The inequalities refer to slopes. Write $A=A(X), U=U(X)$ and
$y=U-z,\ u=A-w$. The ending vertex $(x,y)$ and starting vertex $(u,v)$
move weakly northeast as the threshold decreases. Each traces a path
from $(0,0)$ to $(A,U)$ on filling jumps with unit steps and padding
the ends. It passes through the vertices at all ties and at all cuts.
Indeed only $x,v$ can grow on entering a tie and only $y,u$
on leaving it. At the highest exterior
cut $x=v=0$, at the lowest $z=w=0$. So the ending path is padded
vertically at the start and horizontally at the end, and the starting
path conversely. We use subscripts for points
and superscripts for sets where necessary.

\begin{lemma}[\HSSauthors, \S2, adapted]\label{lem:separate}
At every threshold $x\le u$ and $v\le y$. At the event of $a\prec b$
in $X$,
\begin{equation}\label{eq:sep}
 x_a<x_b,\qquad y_a>y_b,\qquad u_a<u_b,\qquad v_a>v_b .
\end{equation}
Consequently the ending paths distinguish the points of $X$. In
particular, with $N=|P|$,
\begin{equation}\label{eq:crude}
 |X|\le\binom{S(X)}{A(X)},\qquad
 \log N\le B+\mu h,\qquad S(P)\le 2h-2.
\end{equation}
\end{lemma}
\begin{proof}
Joining the two cap chains at the point gives $x+w\le A$, and joining
the two cups gives $z+v\le U$. Distinct incident edges have distinct
slopes, so the slope conditions across a join are strict. At the event
one can append $ab$ to either ending chain at $a$ or prepend it to
either starting chain at $b$, proving \eqref{eq:sep}. The two ending
vertices are incomparable in the coordinate order. No single path
contains both, proving the binomial bound. All paths on $P$ have length
$S(P)$ and by \eqref{eq:prob} each has mass at least $2^{-B-\mu h}$,
since $R_0(ph-A(P))\ge0$ also at $p=1/2$. Sum their masses.
\end{proof}

\subsection*{Two sweeps}
A sweep is a sequence of linear orders in which a pair changes order
at most once. A row is the transition between successive orders. For
the ending path of $a$ let $k_r(a)$ be the column of north step $r$,
and $t_r(a)=k_r(a)+r$ its time of completion.

\begin{lemma}[\HSSauthors, Lemma 3.1, formal slopes]\label{lem:sweep}
There are sweeps $\pi_0,\ldots,\pi_U$ and $\sigma_0,\ldots,\sigma_A$
of $X$, both going from $\prec$ to its reverse. For $a\prec b$ let
$r$ be the exchange from $\pi_{r-1}$ to $\pi_r$ and $l$ the index
of the exchange from $\sigma_l$ to $\sigma_{l+1}$. At $\theta_{ab}$,
\begin{equation}\label{eq:sweep}
 y_b<r\le y_a,\qquad k_r(a)\le x_a\le l<x_b\le k_r(b).
\end{equation}
\end{lemma}
\begin{proof}
For an integer $j$ between $0$ and $U$, activate $cb$, $c\prec b$,
when $y_c(\theta_{cb})\le j$. For each such pair draw arrows $d\to b$
for $d=c$ and for $c\prec d\prec b$ with $\theta_{cd}<\theta_{cb}$.
All arrows go forward in $\prec$.
Invert a pair from its initial order precisely if there is a directed
path from the earlier point to the later one.

This specifies a linear order $\pi_j$. Indeed on $a\prec b\prec e$
two short inversions imply the long inversion by concatenation.
A path from $a$ to $e$ either visits $b$ or contains an arrow $d\to f$
skipping $b$. Let $cf$ generate that arrow. If $\theta_{cb}<\theta_{cf}$
then $b\to f$. Otherwise $cb$ is active by monotonicity of $y_c$
and gives $d\to b$, since $d=c$ or $\theta_{cd}<\theta_{cf}<\theta_{cb}$.
Thus a long inversion implies at least one short inversion.
These tests exclude the two cyclic orientations.

For $a\prec b$ and $\theta=\theta_{ab}$ we claim
\begin{equation}\label{eq:force}
 y_a(\theta)\le j\quad\Longrightarrow\quad b<_{\pi_j}a
 \quad\Longrightarrow\quad y_b(\theta)< j.
\end{equation}
The first implication uses a single arrow. For the second, take
a path of arrows from $a$ to $b$ and place its points in the order at
$\theta$, where $a,b$ are tied. Let $d\to f$ be its first arrow whose head
is at or below the tie. Its tail is on or above the tie, because the path
starts at $a$. For the active pair $cf$ giving this arrow,
$\theta_{cf}\le\theta_{df}\le\theta$, the first inequality by
\eqref{eq:bet} and the second by the order of $d,f$ at the tie.
If $c\prec d$, then $\theta_{cd}<\theta_{cf}$, so $c$ is still
above $d$. Hence $\theta_{cb}\le\theta$. If $f\prec b$, then
$\theta_{fb}>\theta$ since $f$ is below the tie, and
\eqref{eq:bet} gives $\theta_{cf}<\theta_{cb}$. If $f=b$ the
last comparison is equality. Now
\[
 y_b(\theta)\le y_b(\theta_{cb})<y_c(\theta_{cb})
 \le y_c(\theta_{cf})\le j .
\]
The arrows accumulate as $j$ increases. Formula \eqref{eq:force}
gives no inversions at zero, all at $U$, and $y_b<r\le y_a$.
Thus $a$ has completed step $r$ at the tie and $b$ has yet to do so,
giving the two outer column inequalities.

Use the row construction with slopes negated. Its ending vertices
at the corresponding event are $(z,A-x)$. Take $\sigma_i$ to be
the reverse of the new row order at $A-i$. Its exchange at index $l$
corresponds to row $A-l$ of that sweep. The row inequalities read
$A-x_b<A-l\le A-x_a$, that is, $x_a\le l<x_b$.
\end{proof}

\subsection*{Visits and evaluation}
Let $X_M$ be the set of points whose ending path visits $M=(i,j)$,
including interpolated vertices. For a pair in $X_M$ its two event
vertices are either both strictly earlier than $M$ on their respective
paths or both strictly later, by incomparability. Call the edge before
or after $M$ accordingly. In the former case \eqref{eq:sweep} gives
$r\le j$ and $l<i$, in the latter $r>j$ and $l\ge i$. Thus
\begin{equation}\label{eq:order}
 O_M=\pi_j|_{X_M}=\sigma_i|_{X_M}
\end{equation}
inverts exactly the before-edges. Say $a$ attains $M$ at a threshold
when its actual ending ranks there give $M$. So a visit can be at an
interpolated vertex, an attainment cannot. If $a$ attains $M$ at
$\theta$, an incident edge in $X_M$ is before $M$ exactly when its
slope exceeds $\theta$, by monotonicity. Equality is impossible.
In particular the comparison of $a$ with each other visitor in $O_M$
agrees with their comparison in the order at $\theta$. No common
attainment time for the visitors is required.

A \emph{mark} in $X$ on a nonempty $Z\subseteq X$ is a vertex $M$
attained by each $a\in Z$ at an event $ab$ with $b\in X\setminus\{a\}$.
We call such an edge a realization. A mark is interior in path time,
by \eqref{eq:sep}. To evaluate ranks at $M$ at $a$, take the earliest event of $P$, that is,
the one with the largest label, at which $a$ attains $M$ in $X$. We call it
the evaluation event. It need not involve $a$. Keep this threshold
fixed even when taking ranks on a smaller set. We denote such ranks
by $x_a^Y(M)$, etc. All edges of a before-cap are before $M$, and
similarly for after-caps and cups.

\begin{lemma}[\HSSauthors, (3.2)--(3.3), adapted]\label{lem:split}
For any nonempty $Y\subseteq Z$ the ranks $x,w$ in $Y$ at $M$ count
the longest ending before-cap and starting after-cap at the point.
The ranks $z,v$ count the longest ending after-cup and starting
before-cup. In particular
\begin{equation}\label{eq:split}
 A(Y)=\max_{a\in Y}(x_a^Y(M)+w_a^Y(M)),\qquad
 U(Y)=\max_{a\in Y}(z_a^Y(M)+v_a^Y(M)).
\end{equation}
\end{lemma}
\begin{proof}
At a common vertex of consecutive edges an after-edge followed by
a before-edge increases slope, by the attainment test above. Every
cap therefore splits into before-edges followed by after-edges. For
a cup the only possible order is after followed by before. Testing
the final edge of an ending piece or first edge of a starting piece
now gives the claimed maxima, with empty pieces allowed. Split a
longest chain at the transition for one direction of \eqref{eq:split}.
For the reverse direction join maximizing pieces there, using
strictness across the evaluation threshold.
\end{proof}

\section{Comparison and the reduction}\label{sec:reduction}
\subsection*{A guide to the rest of the proof}
This part is informal, and the definitions follow. We assume that $P$ is
larger than Theorem \ref{th:main} allows. A \emph{selection} at a point
consists of $n=h+s$ steps, not necessarily consecutive, of its ending path on
$P$. A \emph{copy} is a point with a selection. The number $s$ is the
\emph{scale}. In Section \ref{sec:selection} we also use selections of any number of
steps. The selections are made once, and we keep only copies with a common endpoint. What changes is a set
$X\subseteq P$ assigned to each copy, which contains its point. At first
$X=P$. Each step of an iteration replaces a parameter $W$ by $3W/4$, and
with $W$ three lengths $D>D_1>D_2$ decrease. The excess $E(X)$ is at most $D$.
We count sets in balls of radius $D_1$ and bounds in balls of radius $D_2$,
for the distance between heights of selected words.

A \emph{mark} on a set of points is a vertex that the path of each of these points attains at
a swap of this point with another point of $X$. A \emph{bound} consists of a mark on a set of points, its carrier, two limits and a
budget. A left bound limits the caps before the mark and the cups after it that end
at a point of the carrier. A right bound limits the caps after the mark and the cups
before it that start there. A bound is tight at a selection that has been compared
with it and almost uses up the limits. If at each point of a set one selection makes
the same two opposite bounds tight, these control the maximum cap or the
maximum cup of the set, according to their order. Three alternating bounds that are
tight at one selection per point do both and make the excess of the set small (Lemma
\ref{lem:tight}). The problem is to use few different
bounds locally. A \emph{test} is an inequality for the height of the
selected word at one time. If it is close to equality at a copy of the receiving
list, which has been compared with the bound, the bound is tight there.

In Section \ref{sec:selection} we choose the selections. For each admissible
system of comparisons that is needed later, only few copies fail. Sections
\ref{sec:group} and \ref{sec:walk} contain two tools, a grouping lemma and a
lemma on walks between two lists. In Section \ref{sec:exchange} we consider two
copies that exchange in a sweep of $X$. Each direction in which such an exchange
succeeds gives two complementary bounds, one at each copy, and a test for the
receiving copy. But we need alternating tight bounds at a
\emph{single} selection. In Section \ref{sec:perturb} we perturb auxiliary words
near the selected ones. This enlarges the list, and for most members of the enlarged
list only few groups of times contain a listed test that is very close to equality. In
Section \ref{sec:cuts} we take a family of pairs of a member and the index of a test,
maximal subject to a condition on the number of bounds that occur locally, and deduce
that at many members no cut separates the left from the right marks of these bounds. So there are three alternating bounds.
This proves Proposition \ref{prop:reduction}, which we iterate in Section
\ref{sec:iteration}. The table lists frequent notation.
\begin{center}\small
\begin{tabular}{@{}ll@{}}
$H$, $L$, $\Lambda$&$h+2$, $\lceil\log H\rceil$ and a large integer\\
$t$, $b$&$s/\Lambda$, and the error $10t$ in comparisons\\
$\HH$&$2^{t/\Lambda}$, more than any fixed power of $H$ but only $2^{o(t)}$\\
$W$, $\LL$, $F$&the parameter of the iteration, $W+s/W^{1/4}$ and $2^{\Lambda\LL}$\\
$D$, $D_1$, $D_2$, $d$&the bound for $E(X)$, the two radii, and the tolerance of a tight bound\\
$\Om_0$, $I$, $\Om$, $\TO$&the list of copies, a sublist, its survivors, and $\Om$ with knots and orders\\
$\mathcal J$, $X'$&the label of a copy, and the set of points with this label\\
$e$, $P_e$, $N_e$&the index of a test, the points where it may apply, and a small exceptional list\\
$V$, $W_i$&the selected word, and a word near it that is used in piece $i$\\
$x$, $\varpi$&the knots and the orders of positions in the perturbation\\
$c_i$, $Z_i$&the full record in piece $i$, and the height that it determines
\end{tabular}
\end{center}

\subsection*{Clock, bounds and tightness}
A rank family consists of all the ending paths, or all the starting
paths, of a single nonempty subset. We use a single clock for all these
families together and for an additional copy of the ending paths on $P$,
called primary. It starts with all paths at the origin, runs through
all events and cuts of $P$ in order, at each of which every path is at its
vertex, and ends with all paths at their ends. In between, one path at a time makes
its unit steps, one per tick. The primary paths count as separate paths. Each
event has a stationary slot. There are finitely many events, cuts and subsets, so the clock is finite, and its length does not
matter. A selection $V$ at a point consists of some of its
primary steps, read in order. On the clock write $f_1,f_2$ for its
coordinates, $(a,c)$ for its endpoint, and $f_i(M)$ for the values
at the evaluation event of $M$ at this point in the assigned set $X$. The word time on this clock is $f_1+f_2$.

A comparison with a rank family $C$ containing the point, with error
$b\ge0$, means that for all clock intervals $(u,v]$, possibly empty, and both
coordinates
\begin{equation}\label{eq:compare}
 f_i(v)-f_i(u)\le C_i(v)-C_i(u)+b.
\end{equation}
Here $C_i$ is the corresponding coordinate at the point. A bound in
$X$ consists of its side, a carrier $\varnothing\ne Z\subseteq X$,
a mark on $Z$, nonnegative integer entries $(l_1,l_2)$, and an integer
budget $T\ge ql_1+pl_2$. It covers the points of $Z$. On the left
require $(x^Z,z^Z)\le(l_1,l_2)$ at the mark, and on the right
$(w^Z,v^Z)\le(l_1,l_2)$, throughout $Z$. These rank bounds persist
in subsets. At a selection of a covered point, comparison for this bound means
comparison with a family on the carrier $Z$, the ending family for a left
bound and the starting family for a right bound.
Prefix and suffix instances of \eqref{eq:compare} give the following
table, with mark denoted by its side.
\begin{equation}\label{eq:slacks}
\begin{array}{c|cc|cc}
 &\text{cap}&\text{cup}&\alpha&\beta\\ \hline
 \lefts& f_1(\lefts)\le l_1+b& c-f_2(\lefts)\le l_2+b&1&2pc\\
 \rights& a-f_1(\rights)\le l_1+b& f_2(\rights)\le l_2+b&-1&2qa
\end{array}
\end{equation}
In fact the two relevant rank increments are $x^Z,z^Z$ on the left
and $w^Z,v^Z$ on the right. Denote the two right sides minus their
left sides by $d_1,d_2$. At selected time $v$ of the mark, substitution
gives the weighted form of \HSSauthors\ (3.6)
\begin{equation}\label{eq:id}
 \alpha J_V(v)+\Delta=2T-\beta+2b,\qquad
 \Delta=2(T-ql_1-pl_2+qd_1+pd_2).
\end{equation}
Call a bound $d$-tight at a selection if it covers the point, comparison
holds with error $b$, and $d_1,d_2\le d$. It suffices under comparison that
$\Delta\le 2\eps d$. Put $\Theta=\lceil C_0\rceil+2$. Opposite bounds
are complementary if their budgets sum to $\Theta$. At compared
selections of common endpoint, possibly at different points, their
selected times $v_L,v_R$ satisfy
\begin{equation}\label{eq:diff}
 J_{V_R}(v_R)-J_{V_L}(v_L)
 =2(qa+pc-\Theta)-4b+\Delta_L+\Delta_R .
\end{equation}

\begin{lemma}[\HSSauthors, Lemma 3.5, with budgets]\label{lem:tight}
Suppose each point of a nonempty $Y$ has one selection making the
same two opposite bounds in $X$ $d$-tight, with common $a,c,b$.
If $\rights\le\lefts$ in path order, then $A(Y)\le a+2d$.
If $\lefts\le\rights$, then $U(Y)\le c+2d$.
A common triple in weak path order of types
$\lefts\rights\lefts$ or $\rights\lefts\rights$, $d$-tight
at one such selection per point, implies $S(Y)\le a+c+4d$.
Repetition of a bound is allowed.
\end{lemma}
\begin{proof}
Suppress the point. The right bound gives $w^Y(\rights)\le
a-f_1(\rights)+d$ and $v^Y(\rights)\le f_2(\rights)+d$.
Let $Z$ be the left carrier with entries $(l_1,l_2)$. Both marks are
evaluated in $X$, different ones in their path order by
monotonicity and equal ones at the same slot. The right mark need not be a mark
on $Z$, and $x^Z(\rights)$ is the rank on $Z$ at its slot. For $\rights\le\lefts$, comparison on $Z$ between
the two slots and left tightness give
\[
 x^Y(\rights)\le x^Z(\rights)
 \le l_1+b-f_1(\lefts)+f_1(\rights)\le f_1(\rights)+d.
\]
For $\lefts\le\rights$, use $y^Z=U(Z)-z^Z$ instead to obtain
\[
 z^Y(\rights)\le z^Z(\rights)
 \le l_2+b+f_2(\lefts)-f_2(\rights)\le c-f_2(\rights)+d .
\]
Add the appropriate right estimate and apply \eqref{eq:split} at
$\rights$. The consecutive pairs of the triple give both orders.
\end{proof}

\subsection*{Parameters and local counts}
Throughout the proof a list is a finite set of labelled occurrences
called copies. Frequencies $\dn_I$ use counting measure divided by
$|I|$. Orders on points tie their copies unless specified otherwise.
Each copy has a reference, such as the height $J_V$ of its selected word. A
ball of radius $r$ consists of all copies whose references have distance at
most $r$ from a center. At fixed word length $n$ the center can be any real
function on $\{0,\ldots,n\}$, and we use the supremum norm and constant
extension. The center need not occur on the list. The local count $\cN_r(X)$ of attached data $X$ is the maximum
number of distinct values on the copies in one ball of radius $r$. Unless
another reference is specified, use $J_V$.

Suppose \eqref{eq:main}, including the stronger endpoint assertion,
fails for fixed $\eps$. Then the excess of $\log N$ over $B$, divided by
$L=\lceil\log H\rceil$ with $H=h+2$, is unbounded. We choose the parameters
in the following order. First take an integer $\Lambda$, which will tend to
infinity, and following the scales of \HSSauthors\ (\S3) set
\begin{equation}\label{eq:large}
 N_0=\lfloor\sqrt\Lambda\rfloor,\quad W_0=\Lambda^{16},\quad
 \rho_0=2^{W_0},\quad K_0=\rho_0^{32}.
\end{equation}
These depend only on $\Lambda$. Then choose an instance, allowing $p$ to vary,
with $(\log N-B)/L>4\Lambda K_0$. Finally define $t_0$ with the $L$
of this instance, so that
\begin{equation}\label{eq:contra}
 t_0=K_0 L,\qquad \log N>B+4\Lambda t_0 .
\end{equation}
By \eqref{eq:crude} and $\mu\le1$, $h>4\Lambda t_0$ and $L>32 W_0$.
A scale is given by an integer $\Lambda t_0\le s\le h$. Set
\begin{equation}\label{eq:scale}
 t=s/\Lambda,\quad n=h+s,\quad b=10t,\quad \HH=2^{t/\Lambda}.
\end{equation}
At this scale take one copy for every point and choice of $n$ primary
steps there, including distinct choices yielding the same word.
With the scale fixed use a second parameter, a real number $W$ with
$3W_0/4<W\le L$, and put
\begin{equation}\label{eq:scales}
\begin{aligned}
 \rho&=2^W,& D&=s\rho^{16},&D_1&=s\rho^{12},&D_2&=s\rho^9,\\
 d&=\lfloor D_1/10\rfloor,& \LL&=W+s/W^{1/4},&
 F&=2^{\Lambda\LL}.
\end{aligned}
\end{equation}
Here $\Lambda,N_0,W_0,\rho_0,K_0,L,t_0,s,n,d$ and the entries and budgets of
bounds are integers. The other quantities, such as $t,b,W,D,D_1,D_2$, are real
numbers.

All asymptotic statements below are uniform along \eqref{eq:contra}
over the parameters in their ranges. Constants may depend on $\eps$.
We will use
\begin{equation}\label{eq:asym}
\begin{gathered}
 H^{O(1)}=\HH^{o(1)},\qquad \HH^{O(1)}=2^{o(t)},\qquad N_0t=o(s),\\
 D\le H^{O(1)},\qquad \log D=O(\LL),\qquad \Lambda\LL=o(\log\HH).
\end{gathered}
\end{equation}
Indeed $L\le t/K_0$, $\log\HH=s/\Lambda^2$, $2^W\le2H$,
$\log s=O(s^{3/4})$ and $W\le s$. Also
$\Lambda\LL=O(s/K_0+s/\Lambda^3)$. In particular $D$ is allowed
to exceed all the path lengths.

\begin{proposition}[Weighted reduction after \HSSauthors, Lemma 3.7]\label{prop:reduction}
For sufficiently large $\Lambda$ there are a scale and a nonempty
list $\Om_0$ of its copies with common selected endpoint $(a,c)$
satisfying $qa+pc\ge C_0+\gamma s$, with the following property.
Take any $W$ in \eqref{eq:scales} and any nonempty sublist $I\subseteq\Om_0$.
Give each copy a set $X\subseteq P$ containing its point. Suppose
\begin{equation}\label{eq:assume}
 E(X)\le D \text{ at every copy},\qquad
 M\,|\Om_0|/|I|\le\HH^{1/\sqrt\Lambda},\quad M=\cN_{D_1}(X).
\end{equation}
Then $W>W_0$. At least $|I|/4$ of these copies can each be given an
alternating triple of bounds in its assigned $X$, as in Lemma \ref{lem:tight}.
The three bounds are $d$-tight at the selection of the copy, with $d$
from \eqref{eq:scales} and comparison error $b=10t$. For each fixed $X$ and
each $D_2$-ball, the triples of all copies in the ball with this $X$ use at
most $F^2$ distinct bounds in total.
\end{proposition}
Here is how the quantifiers enter the proof. We first construct
$\Om_0$ so that for any suitably restricted system of rank families,
all but a small fraction of the copies pass their comparisons.
The families can then be chosen in response to the assignment.

\section{Choosing the selections}\label{sec:selection}
First we need a way of finding nearby choices that account for all
the steps left out at a point.

\begin{lemma}[\HSSauthors, Lemma 4.2]\label{lem:circle}
Some subsets of positions of a two-letter word are labelled by one
of their members. Give all others label zero. There is a subset $U$
of label zero such that for each $i\notin U$ there is a subset $V$ of label
$i$, depending on $i$, that satisfies
\begin{equation}\label{eq:circle}
 \big||V|-|U|\big|\le1,\qquad
 \big||V\cap I\cap B'|-|U\cap I\cap B'|\big|\le1
\end{equation}
for every interval $I$ and either letter class $B'$.
\end{lemma}
\begin{proof}
Linearly sort the positions by letter, preserving order within each
class. Choose a set of fixed positions always to include. Arrange
the remaining $r$ free positions and a symbol $0$ on an oriented
circle up to rotation. Delete the fixed positions from the sorted order and put $0$ first.
We call the result the free order. Predecessors, successors and consecutive
elements below always refer to it, and it changes when the set of fixed positions
changes. The symbol $0$ can be a predecessor but is never selected. For each gap,
read clockwise starting there, and include a free $i$ if its predecessor occurs
earlier in this reading. Assign the
gap the label of this selection with the fixed positions included.

Moving the start across $i\ne0$ puts $i$ in and takes its free successor
out if there is one. Among the free prefix counts only that through $i$
changes, increasing by one. Of the two arcs between two gaps take the
one without $0$ and move the start along it. The count on each prefix of the sorted order
then grows by zero or one. An interval is the difference of two prefixes, so the
numbers of positions that the two selections have in it differ by at most one. This proves both estimates for any two gaps.

We count over all fixed sets and all circles together. A circle has $r+1$
gaps and so $r+1$ labels. Let $a_0$ count circles displaying
all free labels once and one zero, and $a_1$ those displaying all free
labels once and one fixed label. Now count circles together with one erased
gap such that the surviving labels are the free ones, each once. Modulo two
this gives
$a_0+a_1$, since an extra occurrence of a free label gives two erasures.
For $r>0$, if the two neighbors of the erased gap are nonconsecutive
in the free order, interchange them, keeping their
separating gap erased. No remaining reading changes the order of any
predecessor pair. This is a fixed-point-free involution.

Otherwise the neighbors are a predecessor $j$ and its successor $i$.
Every surviving reading starts at another gap, so all of these readings meet the two in
one and the same order. One surviving gap has the label $i$. Its selection contains $i$, so
$j$ comes first. Delete $i$ from the circle,
adding it to the fixed set. The remaining gaps correspond to the old
surviving gaps. Their selections agree since $j$ now takes the place
of $i$ as predecessor of the next free position if one exists. This
gives a circle counted by $a_1$, on which the extra fixed label is $i$.
Inversely release the extra fixed label
$i$, insert it just after its predecessor in the new free order, and erase the gap
between them. This includes the reduction to a circle with only $0$.
The case originally having $r=0$ gives one more erasure. Hence
$a_0+a_1\equiv a_1+1\pmod 2$. A circle counted by $a_0$ gives $U$
at the zero gap and a witness for each omission, which must be free.
\end{proof}

A request at a copy specifies a rank family containing its point
and asks for \eqref{eq:compare}. In this section balls use raw heights
of words with constant extension, and the center can be a word of any length. Fix
$0<\kappa<\min(\delta,-\log(1-\eps))/100$ and let $\eta=\HH^{-3}$.

\begin{lemma}[Weighted selection after \HSSauthors, Lemma 4.1]\label{lem:select}
At some scale there is a list of $M_s\ge 2^B$ copies with both properties
below.
\begin{enumerate}
\item For every request system involving at most $2^{\kappa t}$
different families in each $30t$-ball, the number of copies failing
one or more requests is at most $\eta M_s$.
\item Except at most $\eta M_s$ copies, each can be assigned a word of
length $n$ within $30t$ of its selection, with multiplicity at most
$M_0=\lfloor M_s2^{\delta s-B}\rfloor$ for each word.
\end{enumerate}
\end{lemma}
\begin{proof}
At every scale build a dictionary of words of length $n$ and mark some
copies by recording a failed family at each. A copy is covered when
it is marked or all length $n$ words within $30t$ are in the dictionary.
Start empty. A round may add at most $2^{B-\delta s/2}$ words and mark
uncovered copies using at most $2^{\kappa t}$ distinct families per
$30t$-ball for the new marks. It may also do only one of the two. Perform a
round whenever one can cover more than an $\eta$ fraction of the copies still
uncovered, and stop otherwise.
There are at most $N2^{2h}\le2^{4h}$ copies initially by
\eqref{eq:crude}. Since $1-\eta\le 2^{-\eta}$ there are
$O(h/\eta)=2^{o(t)}$ rounds. Thus at termination
\begin{equation}\label{eq:dict}
 |\DD_t|\le2^{B-\delta s/3},\qquad
 \text{families recorded per }30t\text{-ball}\le2^{\kappa t+o(t)},
\end{equation}
where $\DD_t$ denotes the final dictionary.

Suppose fewer than $2^B$ copies remain uncovered at each scale.
Exclude all their underlying points, at most $h2^B$ in number.
At any remaining point consider all subsets of primary steps there.
A marked selection determines its scale $t'$ by its size. For its
recorded family take a coordinate and a shortest clock interval
$(u,v]$ violating comparison there. The increment of selection minus
family on this interval is $\lfloor10t'\rfloor+1$. Indeed all
one-step changes are at most one in absolute value, and deleting
either end must eliminate the violation. Both end changes are $+1$.
Every prefix increment lies between zero and the final increment,
since a negative one would leave a shorter violating suffix and
a larger one would already violate. Label this selection by the final
primary step of the interval. All other selections have label zero.

Apply Lemma \ref{lem:circle} at this point. Write
$t=\max(t_0,(|U|-h)/\Lambda)$ and $s=\Lambda t$. This is a permitted
scale by \eqref{eq:crude}. Each omitted position is the end of a
witness interval at a scale $t'$ with $|t'-t|\le1/\Lambda$ by
\eqref{eq:circle}. If $t$ is clipped at $t_0$, this holds because the length
of the witness is at least $h+\Lambda t_0$ and at most
$|U|+1\le h+\Lambda t_0+1$.
For each coordinate separately choose the interval of the last
omission still uncovered, continuing backwards until all omissions
of that letter are covered. Within a coordinate the chosen intervals
are disjoint, as all remaining omissions are at or before the left
endpoint.

Construct a word $w$ on the clock. In a coordinate outside these
intervals use the primary steps of that letter, all in $U$. Inside
each interval follow the increments of the corresponding coordinate of the
recorded family at the point. At its end, right after the omitted primary
step and before the next clock slot, insert a run of that letter so the
total increment equals that of $U$ on the interval. Its length is
within one of $\lfloor10t'\rfloor+1$ by \eqref{eq:circle}, in particular
at least $8t$. Overlap between the two coordinates causes no conflict.
Each ordinary clock step can supply just one letter, and the runs occur
at distinct omitted primary steps, with all other paths paused during
insertion. No stationary event lies inside a run.

At an intermediate clock slot of an interval the difference from $U$
in this coordinate is bounded by $\lfloor10t'\rfloor+2$, using the
prefix increment estimate and \eqref{eq:circle} on that letter.
The run removes the discrepancy. At every slot the difference from any
chosen witness is at most one larger, by \eqref{eq:circle} on prefixes.
Thus coordinate errors are at most $12t$ even during the runs.
By \eqref{eq:paths} the word $w$ lies within $24t$ of $U$ and every
chosen witness. It has the letter counts of $U$. For $t>t_0$, $U$
has length $n$ and is covered but unmarked, so $w\in\DD_t$.

We describe how to encode the point with $w$. For $m$ intervals record, separately for each coordinate, the primary vertex
at the open left end of each interval and the one after its last step. Record
the letter, start and length of each run in $w$, and the
offset of the new coordinate from its source on each interval before
its run and on each gap. The sources are family coordinates on the
intervals and primary coordinates elsewhere. Record also scale,
length and $m$. All these integers, using $s$ for scale, are of
magnitude $O(h+1)$, so the number of such data is $H^{O(m+1)}$.
Given $w$, include the recorded families of the intervals. For each
there are at most three possible witness sizes by \eqref{eq:circle}. The
witness lies in the $30t'$-ball centered at $w$, since $24t\le30t'$, so
\eqref{eq:dict} at scale $t'$ bounds these extra choices.
In total the data other than $w$ cost at most
$H^{O(1)}2^{2\kappa mt}$ possibilities, since $\log H=o(t)$.

To check injectivity suppose two distinct points have identical data.
Each recorded vertex is on both primary paths. At their
mutual stationary event the two primary vertices are incomparable by
\eqref{eq:sep}, hence strictly on the same side of every such vertex. Thus in each
coordinate both encodings are in the same interval or gap, with the
same offset and the same source family, or both use primary coordinates.
In particular any family so used contains both points. By
\eqref{eq:sep} the new first coordinate at the earlier point is strictly
smaller and the second strictly larger than at the other point,
even if the two coordinates use different families. The two resulting
vertices cannot both lie on $w$. This proves injectivity without
encoding any clock slot.

For fixed run data and length, the words with the prescribed letters in the
runs have total probability at most $q^{8mt}$ under the product law. Each
possible $w$ has mass at least $2^{-B-\mu s}$ by \eqref{eq:prob}, since
$|U|\le h+s$ and $R_0(ph-a)\ge0$ for its east count. The quotient bounds the
number of possible $w$. Thus at $t=t_0$ there are at
most $H^{O(1)}2^{B+\Lambda t_0}$ descriptions for fixed $m$.
At $t>t_0$ the dictionary gives a second bound, so for fixed $t,m$
the number is at most
\begin{equation}\label{eq:desc}
 H^{O(1)}2^B\min\big\{2^{\mu s-(8\mu-2\kappa)mt},
                     2^{2\kappa mt-\delta s/3}\big\}.
\end{equation}
Use the first term when $mt\ge s/4$ and the second otherwise.
In either case the minimum is at most one. Summing over at most
$H^{O(1)}$ possibilities for $s,m$ and including the excluded points
contradicts \eqref{eq:contra}.

Take a terminal uncovered list of size $M_s\ge2^B$. Given the requests
in the first assertion, marking each failing copy with one failure
would be an admissible round, so the stopping rule gives that assertion.
Assign nearby words greedily subject to capacity $M_0$, also words from the
dictionary. In the end all words near an unassigned copy are saturated. The
saturated words number at most $M_s/M_0\le2^{1+B-\delta s}\le 2^{B-\delta s/2}$
for large $\Lambda$. Adding them to the dictionary covers all
unassigned copies. The same stopping rule proves the second assertion.
\end{proof}

\begin{lemma}[Centered variation after \HSSauthors, (4.2)]\label{lem:variation}
On a sublist of size $(1-o(1))M_s$ all copies have assigned words,
satisfy the premise of \eqref{eq:margin} for their selected endpoint,
and obey, for every $r\le s/L$ disjoint step intervals $(u_j,v_j]$
of total length $l$,
\begin{equation}\label{eq:var}
 \sum_{j=1}^r|J_V(v_j)-J_V(u_j)|\le 8\sqrt{sl}+2000rt .
\end{equation}
\end{lemma}
\begin{proof}
Discard unassigned copies. The assigned east count $a'$ differs from
the selected one by at most $15t$, by the final height. Failure of
the premise implies $R_0(ph-a')>(\mu+2\delta)s-15R_0t$. Each such
assigned word has probability greater than $2^{-B+2\delta s-15R_0t}$.
Since its multiplicity is at most $M_0$, the proportion lost is at
most $2^{-\delta s+15R_0t}=o(1)$.

For fixed disjoint intervals of positive total length and fixed signs, the
signed sum of centered increments of a random word is a sum of $l$
independent mean-zero variables with range of length two. For one
variable the natural logarithm of the moment generating function
has value and derivative zero at zero, and second derivative the
variance under exponential tilting. That variance is at most one,
by comparison with the squared distance to the range midpoint.
Integrating twice and multiplying the independent exponential moments
gives the bound $\exp(lz^2/2)$ at $z>0$ for the sum. By Markov's
inequality the probability of a sum at least $8\sqrt{sl}$ is at most
$\exp(lz^2/2-8z\sqrt{sl})=e^{-32s}$ at $z=8\sqrt{s/l}$.

For each $r$ and large $h$, the intervals and signs can be chosen in at most
$2^r(2h+1)^{2r}\le2^{4s}$ ways. We add the probabilities over all of them.
Every assigned word used here has mass at least
$2^{-B-\mu s-15R_0t}$, by the upper bound on the selected east count
when $R_0>0$. This bounds the number of bad words, and each
word has at most $M_0$ of the $M_s$ copies. The
total exceptional fraction is at most
\[
 h\,2^{4s+(\delta+\mu)s+15R_0t}e^{-32s}=o(1).
\]
Choose the signs giving the sum of absolute increments. Passing
back to $V$ costs at most $60t$ per interval. This proves
\eqref{eq:var}, also for constant extensions by truncation.
\end{proof}

\section{Grouping in a sweep and the primary orders}\label{sec:group}
The next two combinatorial lemmas of \HSSauthors\ work with counting measure
on occurrences. The word probabilities have already been used to
control multiplicities. We keep counting occurrences even when using
centered heights as references.

\begin{lemma}[\HSSauthors, (5.1)]\label{lem:patterns}
Membership in $v$ intervals taken from orders of a sweep gives at most
$1+2v+\binom{2v}{2}$ different patterns. For $v$ intersections of
two such intervals the count is $O((v+1)^2)$.
\end{lemma}
\begin{proof}
Take the two prefixes whose difference gives each interval and arrange
the $2v$ prefixes in sweep order. If two points had the patterns $101$ and
$010$ on three positions, they would exchange their order twice, which is impossible. Before adding bit $j$, the patterns admitting both
extensions have nested sets of ones. Indeed incomparable sets give
$10$ and $01$ on earlier bits and could be extended to the forbidden
pair. A chain of subsets of $j-1$ positions has at most $j$ members.
Thus the increase at bit $j$ is at most $j$. Sum and use $2v$ intervals
for the intersection assertion.
\end{proof}

Here and below intervals of orders include all tied copies of their
points. Use a nonempty list $Y$ with references $z(y)$ in a metric space,
and some rows, in order, of a sweep of the points. At each row the
points are split into levels, which can depend on the row, such that the two
orders of the row agree within each level.
An index $e$ gives a row, a set $V_e$ which is an intersection of
one interval in each order of that row, and a sublist $N_e\subseteq V_e$.
The index set is finite. At $y$ choose a set $E(y)$ of indices
with $y\in V_e\setminus N_e$.
Call $(y,e)$ for $e\in E(y)$ an incidence. Fix a radius $R>0$ and
a parameter $m\to\infty$. Assume each $R$-ball meets at most $m$
levels at each row and
\begin{equation}\label{eq:inc}
 \left|\left\{e\in\bigcup_{\dist(z(y),z(x))\le4R} E(y)
                   \ \middle|\ x\in V_e\setminus N_e\right\}\right|\le m
 \qquad(x\in Y).
\end{equation}
The indices counted here need not belong to $E(x)$. The original partition into parts $c$ has constant reference on each
part. We use two sets of hypotheses.
\begin{enumerate}
\item[(I)] Here $b_*=1$, every part has one member, every $N_e$ is empty, and no sublist is called rare.
\item[(II)] The integer $b_*$ grows faster than every fixed power of $m$. Some sublists are
called rare, among them all $N_e$ and all point fibers. The point fiber of a point is the set of all its copies. For every $x$ and every original part $c$, at most
$|c|/b_*^2$ members of $c$ belong together with $x$ to some rare
set, counting the union over such sets.
\end{enumerate}

\begin{lemma}[\HSSauthors, Lemma 5.1]\label{lem:group}
One can accept some incidences and construct three partitions
$\mathcal F_1,\mathcal F_2,\mathcal F_3$. Each part lies in an
$R$-ball and in case (I) has size at most $\lceil m^{160}\rceil$.
\begin{enumerate}
\item Outside an exceptional fraction $o(1)$, zero in case (I),
the unaccepted incidences involve at most $m^{O(1)}$ indices in
each $(R/15)$-ball.
\item Outside a possibly different fraction $o(1)$, each $x$ can
divide the rows into three consecutive intervals, possibly empty,
so that for any accepted $(x,e)$ in interval $j$ the density of
$V_e$ in $\mathcal F_j(x)$ is at most $m^{-5}$. In each of the
three parts containing $x$ every rare density is at most $1/b_*$.
In case (I), if $x$ has an accepted incidence, each point has
density at most $m^{-5}$ in each of these parts.
\end{enumerate}
Here ``outside a fraction'' means that nothing is claimed about the members in
this fraction, and that (1) does not count their incidences. They stay in the
list and in the parts and count in all densities.
The estimates are uniform in the sizes of the lists and the sweep.
\end{lemma}
\begin{proof}
Put $d'=m^{16}$, $\nu=(d')^{-5}$ and $K=\lceil\nu^{-2}\rceil$.
A choice at $x$ is a nonempty subset of $E(x)$ of size at most eight.
There are at most $m^8$, since \eqref{eq:inc} bounds $|E(x)|$ and
one can write a choice in fixed order padding to eight by repeating
its last entry.

\smallskip\noindent\emph{Groups of choices.}
Take groups $B'$ of $Kb_*$ distinct copies in one $R$-ball with no
two sharing a rare set. Use one choice per member, requiring
$\dn_{B'} V_e\le\nu$ for every index in the choices. Continue until
no group can be added using previously unused choices. So each pair of a copy
and a choice is used at most once, but a copy may be in many groups with
different choices. The sum of group sizes is at most
$m^8|Y|$.

Consider an $R$-ball and the unused choices at its copies. Take a
maximal collection of these choices such that their copies are distinct, no two of these copies lie in a common
rare set, and each index occurs in at most $b_*$ of the choices. The collection has fewer than $2Kb_*$ members. Otherwise take that many and
write $B'$ for their copies, $E_{B'}=\bigcup_{x\in B'}E(x)$. By
\eqref{eq:inc} and the diameter bound,
\begin{equation}\label{eq:groupcount}
 \sum_{e\in E_{B'}}\dn_{B'}(V_e\setminus N_e)\le m,\qquad
 |B'\cap N_e|\le1 .
\end{equation}
Fewer than $4m/\nu$ indices in this union have density of $V_e$
larger than $\nu/2$, since $1/(2Kb_*)<\nu/4$. Discard the choices
meeting them, fewer than $4mb_*/\nu<Kb_*$ choices. Any $Kb_*$
remaining ones give another group, since densities increase at
most twofold, a contradiction.

In (I) list all indices in $E(x)$ for the copies $x$ in the maximal
collection, not only those in their choices.
In (II) list the indices used $b_*$ times. The lists have length at
most $b'=2Km$ for large $m$, since in (II) the bound is $16K$.
By maximality every unused choice in the ball contains an index from the list of the
ball. In (II) there can be exceptions, namely at copies that lie together with a chosen
copy in some rare set. They cost at most $2K|c|/b_*$ in each original part.

\smallskip\noindent\emph{Making the exceptions uniform.}
For a family of lists of length at most $b'$ use a tree rooted at
the empty set. At a node $T$ test a list disjoint from it if one
exists, branching by adding each element of that list to $T$.
Test through depth eight but do not branch there. Any set of at most
eight elements meeting every tested list meets all the lists. Follow
the branches within that set, adding a new element at each test,
until the current node meets every list. In particular every minimal
transversal of size $i\le8$ occurs at depth $i$, giving at most
$(b')^i$ such transversals. Only finitely many distinct lists occur.

For each original part $c$ build a separate tree from the lists of the
$R$-balls containing it. A ball that contains one member of $c$ contains all
of $c$. It is enough to remove exceptions for the tested lists, choosing one
corresponding ball per test. The exceptional fraction is at most
$(1+b'+\cdots+(b')^8)2K/b_*=o(1)$ in (II) and zero in (I).
Every remaining unused choice meets all the lists in question.

Put $\xi=R/15$. For each remaining unused choice at $x$ try $i=1,2,\ldots$ in turn. Stop at
the first $i$ for which some subset of size $i$ of the choice meets the
lists of all $R$-balls with center within $(2i-1)\xi$ of $z(x)$, and take
such a subset. Such an $i$ exists since the whole choice qualifies. Reject one
incidence from this subset. In a $\xi$-ball about $z_0$ the chosen
subsets of size $i$ are minimal transversals for the same family,
the lists for centers within $(2i-2)\xi$ of $z_0$. They meet all
these lists by the triangle inequality. For $i>1$ deletion of any
element misses a list with center within $(2i-3)\xi$ of $z(x)$,
which lies in the stated family. For $i=1$ use the list at $z_0$.
Thus at most $\sum_{i=1}^8 i(b')^i$ different rejected indices arise
locally. Reject all incidences at the uniform exceptions and accept
the rest of the undecided incidences. This proves the first conclusion.
Every nonempty choice consisting entirely of accepted incidences
has been used at that copy in some group.

\smallskip\noindent\emph{Witnesses.}
In a group $B'$ call $e\in E_{B'}$ heavy if
$\dn_{B'}V_e\ge1/d'$. By \eqref{eq:groupcount}, which applies also
to a group, at most $2md'$ indices are heavy.
At a member $x$ of $B'$ with choice $T$ a witness is a member of the same
group. It must agree with $x$ in
membership in all heavy $V_e$ and miss every $V_e$ for $e\in T$.
At each row of a heavy index seek a witness strictly to the right
of $x$ on its level in both orders. Also seek one initially to its
right, using the initial order twice with a single level. Witnesses
may differ from row to row.

At any such row partition the group by level and heavy membership
pattern. On a class the two orders coincide. The sets from $T$ contain at most $8\nu|B'|$
members in total, so $x$ has a witness if more than $8\nu|B'|$ members of its class lie strictly to its right.
The copies tied with $x$ lie in every set from $T$, so there are at most $\nu|B'|$ of them, including $x$. Now
let $x$ be leftmost among those members of a class that have no witness. All other such members are tied with $x$ or
lie to its right, so there are at most $9\nu|B'|$ of them in the class, including $x$. There are $O(md')$ rows, at most $m$ levels and
$O((md')^2)$ patterns by Lemma \ref{lem:patterns}. Over all groups
the proportion of copies lacking any required witness is therefore
\[
 O\big(m^8(md')m(md')^2\nu\big)=o(1).
\]
Exempt these copies as centers only, keeping the groups intact.

\smallskip\noindent\emph{Why three intervals suffice.}
Fix a remaining $x$ with an accepted incidence. We say that an interval of rows is good
if there is a group that uses a choice at $x$ and in which no accepted index of $x$ with a row in
the interval is heavy. At a row with accepted incidences reserve
one whose trace goes farthest right on the level of $x$. Such traces
are intervals containing $x$ because the two orders agree there.
In any group choosing the reservation at $x$, a heavy accepted set
at that row would contain the right witness there and force it into
the reserved trace, a contradiction. Hence single rows are good,
also when no reservation is needed.

We cut the rows greedily. The next interval is always the longest good one that begins with the first
remaining row. Suppose that this needs a fourth interval. Extend each of the first three
by the next row. The resulting bad intervals $I_1,I_2,I_3$ overlap
at one row for each neighboring pair. Reserve indices as above on
the two shared rows when possible. Consider the groups whose choice
at $x$ contains all reservations. We can include any six additional
accepted indices in such a choice by the first part of the proof.
If there are no reservations, use any groups at $x$. In each of the groups considered
and for every $j$, there is a heavy accepted index whose row lies in $I_j$ and is not shared.

First fix in each of these groups one witness that is initially to the right
of $x$. The first and second boundary orders are the orders immediately before
the first and second shared row. Now select
three of the fixed witnesses, allowing repetition, as follows, and from the group
of each take one heavy accepted index in each interval indicated.
\[
\begin{array}{ll}
 \text{rightmost at the first boundary}& I_1,I_2\\
 \text{leftmost at the second boundary}& I_2,I_3\\
 \text{rightmost initially}& I_1,I_3
\end{array}
\]
Choose a group including the six resulting indices and the reservations
at $x$. Let $v$ be the fixed witness of this group. It lies in none of the six sets.
Each of them contains $x$ and the witness $w$ from whose group it was taken. Suppose that $v$ comes
after $x$ in both orders of the row of such a set. If $v$ did not come after $w$ in either of them,
$v$ would belong to both intervals that define the set. So $w<v$ in at least one order.
In the same way, if $v$ comes before $x$ in both orders, then $v<w$ in at least one.
The points at $v,w$ are different and cannot be tied because their
memberships differ.

Initially $v$ is to the right of $x$, and the two exchange at most once. If $v$ is on the right throughout $I_2$, the first witness has $w<v$
on both sides of the first boundary, where $v<w$. If it is left
throughout $I_2$, the second witness has $v<w$ on both sides of the
second boundary, where $w<v$. In every other case, also if $v$ changes sides at a shared row, the selected
nonshared rows in $I_1,I_3$ see $v$ on the right and left respectively.
The third witness gives $v<w$ initially, $w<v$ in $I_1$, and $v<w$
in $I_3$. Each outcome contradicts the sweep property. Thus three
good intervals suffice, with empty intervals appended as needed.

\smallskip\noindent\emph{Partitions.}
We form one partition for each of the three interval numbers. Each remaining copy
with an accepted incidence chooses a group that certifies its interval, or any
of its groups if the interval is empty. Exceptions and
copies without accepted incidences choose their original part.
For a fixed interval number, the copies that chose the same group, or the same
original part, form a part, which is contained in this source.
The sources have total size at most $(m^8+1)|Y|$. Exempt members of parts smaller than $m^{-9}$ times
their source size, at a cost of at most $(m^8+1)m^{-9}$ per partition.
Otherwise densities grow by at most $m^9$. A relevant accepted set
has density at most $m^9/d'<m^{-5}$. Rare sets in (II) have density
at most $m^9\max\{1/(Kb_*),1/b_*^2\}\le1/b_*$, using the sharing
condition for original parts. In (I) each point in a group lies with
all its copies there in a chosen set of one of them, so its new density
is at most $m^9\nu<m^{-5}$. Radius and size follow from the sources.
\end{proof}

\subsection*{Transferring intervals to primary orders}
During north step $r$ of the ending path on $X$ at $z$, let $\iota_r(z)$
be the column of the paused primary path, a separate path even if $X=P$. On a set where $\iota_r=i$,
\begin{equation}\label{eq:iota}
 \pi^X_{r-1}=\pi^X_r=\sigma^P_i \qquad\text{in restriction}.
\end{equation}
Indeed take $z\prec z'$ there and read the event $zz'$. If its
exchange row in $X$ is at most $r$, the event at $z'$ precedes its
north step $r$ by \eqref{eq:sweep}, so the primary column exchange
index is $<x^P_{z'}\le i$. If the row is at least $r$, the event at
$z$ follows that step, so the primary index is $\ge x_z^P\ge i$.
The exchange row cannot equal $r$, and the orders agree. This proves
the formal version of \HSSauthors\ (5.3) without any consistency assumption
on the choices of sweeps.

Pad each primary order $\sigma_i^P$ at the end to size $2^{h_0}$,
$h_0=\lceil\log N\rceil$. For an ordinary index $j=(i,l)$,
$0\le l\le h_0$, bisect the padded order $l$ times. Discard padding
and empty sets. Call the resulting intervals cells and write $I_j(z)$
for the one at $z$. The cells at depth $l+1$ refine those at $l$.
There are at most $H^3$ ordinary indices by \eqref{eq:crude}.
Add a special index with the single cell $P$.

\begin{lemma}[Primary cells after \HSSauthors, Lemma 5.2]\label{lem:primary}
There exists a list $\Om_0$ from Lemma \ref{lem:variation} with
$M_s/|\Om_0|\le H^{O(1)}$ and the following properties.
\begin{enumerate}
\item The primary columns split into at most three common consecutive
pieces. All copies of the list have the same selected vertex at the start and at the end of the
clock and right after each primary step that enters a new piece. In particular the endpoint $(a,c)$ is common and satisfies
$qa+pc\ge C_0+\gamma s$.
\item At each copy certain ordinary indices are excluded. All others,
including depth zero and the special index, are available. Each piece
$i$ has an auxiliary word $W_i$ of length $n$ at each copy, with
\begin{equation}\label{eq:Wi}
 \norm{J_{W_i}-J_V}\le1000t,\qquad
 \max_w\dn_{\Om_0}(W_i=w)\le 2^{-B+\delta s+o(t)}.
\end{equation}
For piece $i$ there are two kinds of rare sets, the point fibers and, for
every ordinary index in the piece and every cell of this index, the set of
copies in this cell at which the index is excluded.
Then
\begin{equation}\label{eq:rare}
 \sum_w\max_{T\text{ rare in }i}
      \dn_{\Om_0}(W_i=w,\ T)\le\HH^{-4}.
\end{equation}
\item Make requests at available indices. For each index and cell
consider the requests there by copies of the cell. If each $1000t$-ball
of selected words centered at a length $n$ word meets at most $\HH$
different families among these requests, at most $\HH^{-2}|\Om_0|$
copies fail any request in the whole system.
\end{enumerate}
\end{lemma}
\begin{proof}
Use Lemma \ref{lem:group}(I) on the list from Lemma \ref{lem:variation}
with $m=\HH$, radius $450t$ and selected words as references in the
raw word space of arbitrary lengths. Repeat each primary column order
twice and use the stationary transition between repetitions, with
one level. Give each ordinary cell at that column an index in the
grouping lemma, incident with all its copies. The number of cells
containing any point is at most $H^3\le m$, proving \eqref{eq:inc}.
Outside the density exceptions exclude an ordinary index at a copy
when its incidence is accepted. Depth zero has density one and
cannot be excluded.

For any system as in the last assertion on these copies, a $30t$-ball
meets only $\HH^{O(1)}$ available index-cell pairs by the first
conclusion of grouping. All the selected words there lie within
$60t$ of any one of them. Including the special index, the number
of families in the ball is at most $\HH^{O(1)}\le2^{\kappa t}$.
Extend by empty requests elsewhere and apply Lemma \ref{lem:select}.
At copies without an accepted incidence request the singleton ending
family of their point at $(0,h_0)$. This system qualifies since the
cells are singletons. All these requests fail comparison on totals
because $n>2b$. Thus removing such copies and the density exceptions
still leaves $(1-o(1))M_s$ copies.

The nonempty intervals of the grouping conclusion give the pieces.
Keep a largest class $\Om_0$ agreeing on pieces, their interval
numbers and all the indicated selected boundary vertices. There are
only $H^{O(1)}$ classes, since all coordinates are bounded by $2h$.
This gives the size and endpoint assertions by Lemma \ref{lem:margin}.
For requests on the class extend by empty requests as before.
The failure proportion is at most $\eta M_s/|\Om_0|\le\HH^{-2}$.

Before restriction to the class, label each part of each numbered
partition by the assigned word of any member. Use its label for $W_i$
when the piece has that partition number. Distances are at most
$900t+30t$. Each word labels at most $M_0$ parts per partition, of
size at most $\lceil\HH^{160}\rceil$, proving \eqref{eq:Wi}.
Densities in these parts refer to the whole part, before the restriction to
$\Om_0$. In a part meeting $\Om_0$ each point has density at most $\HH^{-5}$.
If a surviving copy excludes an index of the piece, its entire cell
has that density bound in this part. Thus for any rare $T$ the
number of surviving members in $T$ is at most $\HH^{-5}$ times the
original part size. Sum over the parts labelled $w$, then maximize
over $T$ and sum over $w$. This gives \eqref{eq:rare} since
$\HH^{-5} M_s/|\Om_0|\le\HH^{-4}$.
\end{proof}

We will repeatedly use the following consequence of \eqref{eq:rare}
(\HSSauthors, (7.1)). Form a product of $\Om_0$ with any finite nonempty
auxiliary set, and partition by a record that is a function of $W_i$
and the auxiliary data. Retain a fraction $\HH^{-o(1)}$ and subdivide
each record class into at most $\HH^{o(1)}$ parts. Then
\begin{equation}\label{eq:restrict}
 \frac{\sum_C\max_T |C\cap T|}{\sum_C |C|}\le \HH^{-4+o(1)}
\end{equation}
over the resulting parts $C$, with $T$ rare for that piece, lifted
to the product. The maximum is taken in each part separately. For the proof start from the
partition by the exact word and auxiliary data, where the bound is
\eqref{eq:rare}, and then merge, delete and split. Merging classes does not
increase the numerator, since the maximum of a sum is at most the sum of the
maxima, and neither does deleting copies. Splitting multiplies it at most by the maximum
number of subdivisions, and the denominator loses only the stated
factor. The same reasoning applies with any initial bound on this
normalized sum.

\section{Products of parts of two lists}\label{sec:walk}
We give the walk argument needed to use different partitions for
the different rows of a sweep.

\begin{lemma}[\HSSauthors, Lemma 6.1]\label{lem:walk}
Two nonempty lists are matched bijectively. Identify each with the
same set $Y$ of matches, so that a match has one point on each list. A bounded number of partitions from the two
lists are given on $Y$. A move replaces a match by any member of its
part in one of these partitions. The underlying points are swept from the initial order to its reverse, and the rows are
divided into boundedly many ranges of consecutive rows. A case concerns the exchange of a point of one list with
a point of the other. It consists of the range in which they exchange and of the list whose point comes first in
the initial order.

In each case designate a receiving list and a sending list. Use one
listed partition $G$ on the sending side. At each receiver divide the
range into consecutive intervals, possibly empty. Their number is bounded and
common to the case, and only their ends depend on the receiver. For interval
$j$ use one listed receiver partition $F_j$ common to the case. In each case a fraction $o(1)$ on either list
can be exceptional. Assume a listed partition $F_*$ on the first list
has maximum point density $o(1)$ uniformly in all but parts of total
fraction $o(1)$. As $N_0\to\infty$, some case and $j$ admit a product
of an $F_j$-part and a $G$-part in which every cross pair of matches
is connected by at most $N_0+1$ moves, and a fraction bounded below
by a positive constant consists of nonexceptional pairs in that case
exchanging in interval $j$ of the receiver.
\end{lemma}
\begin{proof}
Otherwise pass to a sequence with the bounded counts fixed on which
the best such fraction tends to zero. Let $b'$ be the number of
partitions. Write $K_F$ for the transition matrix choosing uniformly
in the current $F$-part, $K$ for the mean of all $K_F$, and $a_0=N_0$.
These matrices are symmetric and doubly stochastic. From a uniform
start take an $F$-move, then $t'$ moves with kernel $K$ for $t'$
uniform in $\{0,\ldots,a_0-1\}$, then a $G$-move. Write $c_{F,G}(E)$
for the probability of an ordered endpoint relation $E$. The two
marginals are uniform and reversal interchanges $F,G$. For fixed
endpoint parts every pair in their product has the same probability,
since the first and last kernels have constant rows or columns within
these parts. So the ends are independent and uniform in given
endpoint parts. We call this product uniformity. A product of positive probability therefore has the
required move bound everywhere.

With $G$ fixed let $L_y$ be the row at $y$ of
$a_0^{-1}\sum_{t'=0}^{a_0-1} K^{t'}K_G$, thus omitting the initial
move. For any function $0\le f\le1$ telescoping gives
\begin{equation}\label{eq:tel}
 \left|\sum_z K(y,z)L_z(f)-L_y(f)\right|\le1/a_0 .
\end{equation}
Order the possible ends in any fixed way. Write $P_y$ for the successive
cumulative probabilities of $L_y$, starting at zero. Such a sequence $P$ has one step per end, from the value $u$
before this end to the value $v$ after it. As a function of the end write
$[P]=u^2+uv+v^2$. For
$P=P_y,Q=P_z$, the sequence $(P-Q)^3$ is zero at both ends, so its total variation is at least twice its maximum absolute value. Thus
\begin{equation}\label{eq:cubic}
 2\norm{P-Q}^3\le\sum [P-Q](\Delta P+\Delta Q)
 =2L_z([P])+2L_y([Q])-4 .
\end{equation}
Here $[P-Q]\ge0$ and $|\Delta(P-Q)|\le\Delta P+\Delta Q$.
For the equality substitute $[P-Q]=2[P]+2[Q]-[P+Q]$ and telescope
the cubes of $P,Q,P+Q$ to $1,1,8$. Since $0\le[P_y]\le3$ and
$L_y([P_y])=1$, \eqref{eq:tel} applied to $[P_y]/3$ for each $y$
bounds the mean of $L_z([P_y])$ by $1+3/a_0$ under a uniform $y$
and a $K$-move to $z$. Symmetry gives the other mean. The mean cube
of the distance is at most $6/a_0$, hence at most $6b'/a_0$ under
any prescribed move by domination. The mean distance is $o(1)$.

Use either list for starts, reading the other list at the end of the
walk. A partition from either list still acts on the set $Y$ of
matches. If $E_y$ is the set of permitted ends at $y$, then
\begin{equation}\label{eq:walkstart}
 c_{F,G}(E)=\frac1{|Y|}\sum_{y,z\in Y}K_F(y,z)L_z(E_y).
\end{equation}
In one case let $E$ take the exchanges
through a cutoff in the range depending on the start, possibly none.
We prove
\begin{equation}\label{eq:transfer}
 c_{F,G}(E)=o(1)\quad\Longrightarrow\quad c_{F',G}(E)=o(1)
 \quad\text{for every listed }F'.
\end{equation}
If necessary reverse each order, keeping the rows in their sequence, so that
the start precedes the end initially in the case. We read the end labels in the order that holds just before the range, with a fixed rule for ties. The end set $E_y$ is the suffix strictly
after the starting point in this order intersected with the prefix
strictly before it at the cutoff. Indeed this is exactly the change
in that direction within the prescribed rows, since each distinct
pair exchanges once.

Read $E_y\triangle E_z$ in the label order. There are at most two changes
between its two sides $E_y\setminus E_z$ and $E_z\setminus E_y$. Before the suffixes overlap only one side can occur.
Inside their overlap suppose the cutoff for $y$ comes first. There, at the first cutoff,
the elements of $E_y\setminus E_z$ all come before those of $E_z\setminus E_y$. At the other cutoff they
come after them. A pair exchanges only once, so before the range the order was the one at the first cutoff. Ties cannot meet both sides. This gives at most one further
change inside the overlap, also with $y,z$ interchanged.

Put $\zeta=\EE_y L_y(E_y)$ for uniform $y$. For a uniform $y$ followed
by an $F$-move to $z$, couple $L_y,L_z$ by a common uniform quantile
in label order. The probability both draws belong to their respective
end sets is at least $\zeta^2$. Indeed conditional on the part and
quantile the two starting labels are independent uniform in the part,
giving the square of the fraction marked there. Average the squares.
If both draws are marked, one belongs to the other's end set or the
two draws lie across a change of side. Now fix the starts $y,z$. Then the
draws lie across a given change with
probability at most $\norm{P_y-P_z}$, by the quantile coupling.
By \eqref{eq:walkstart} and symmetry, each cross term has mean
$c_{F,G}(E)$, and the two possible cuts cost at most twice the
mean distance, which tends to zero. Also averaging
\eqref{eq:walkstart} over the first partition replaces $K_F$ by
$K$, so we can apply \eqref{eq:tel} with $f=\ind_{E_y}$. We obtain
\begin{equation}\label{eq:walkmean}
 \zeta^2\le 2c_{F,G}(E)+o(1),\qquad
 \frac1{b'}\sum_{F'}c_{F',G}(E)\le\zeta+1/a_0 .
\end{equation}
These imply \eqref{eq:transfer}.

Now start at receivers in a given case and take prefixes through
interval $j$, empty at exceptional starts. For $F_j,G$ the probability
of just the $j$th interval is $o(1)$ by the contrary assumption,
product uniformity and the exceptional-end marginal. Induct from the
empty prefix, adding this interval for $F_j$ and transferring to all
first partitions after each addition. After the last interval restore the exceptional starts, which
costs $o(1)$. In particular the whole case has probability $o(1)$
with $F_*,G$. Reverse the walk, so that $G$ comes first, and
transfer for the entire range to replace $G$ by $F_*$. This gives the same
conclusion with $F_*,F_*$. Reversal again is harmless,
so in the fixed list order all cases have vanishing probability.
These cases cover all pairs with distinct points. Coincidence has
probability $o(1)$ too, by conditional product uniformity and the
point-density assumption on the first list, using its uniform marginal
for the exceptional parts. This contradicts total probability one.
\end{proof}

\section{Exchanges and integer budgets}\label{sec:exchange}
Fix $\Om_0$ from Lemma \ref{lem:primary} and arbitrary $I,W,X$
as in \eqref{eq:assume}. From here on $z,z'$ often denote copies
as well as their points. For an assigned $X$ the actual path of a
copy is its ending path on $X$. Each copy requests comparison with the ending
family on its own $X$, at the special index. This is
admissible, because a $1000t$-ball centered at a word of length $n$ lies in a
$D_1$-ball and meets at most $M\le\HH$ sets $X$. Remove failures, at most $\HH^{-2}|\Om_0|$.

\begin{lemma}[Band estimate after \HSSauthors, (7.2)--(7.4)]\label{lem:band}
Every remaining copy satisfies
\begin{equation}\label{eq:actual}
 A(X)\ge a-b,\quad U(X)\ge c-b,\quad E(X)\ge s-2b .
\end{equation}
Actual and selected times at each clock slot differ by at most $2D$,
and the raw height functions differ by at most $2D$.
Put
\[
 b_1=10/\eps,\qquad b_2=(2b_1+8)/(2\eps),\qquad
 b_3=2+b_1+b_2 .
\]
For two copies of the same $X$, possibly identical, assume their
selected heights $J$ differ by at most $3D$ at time $u$. Nothing is assumed
about them at the other time $v$. If at times
$u,v$ on the respective actual paths one coordinate differs by at most
$d'\le b_1D$, then
\begin{equation}\label{eq:band}
 |u-v|\le (2d'+8D)/(2p).
\end{equation}
In particular at times $u=t_r(z)$ and $v=t_r(z')$ the levels
$k_r(z),k_r(z')$ differ by at most $b_1D$ under that height assumption.
\end{lemma}
\begin{proof}
Comparison on totals proves \eqref{eq:actual}. At a clock slot split
each path into prefix and suffix. The four actual coordinate increments
minus the corresponding selected ones are each at least $-b$ and sum
to $E(X)-s$. The lower bounds for three of them show that the fourth is at
most $E(X)-s+3b\le D$, and the time
and height bounds follow, using \eqref{eq:paths}.

Time is twice either coordinate plus or minus raw height. Compare
actual heights to selected ones at the two times, the two selections
to each other at $u$, and the second selection between $u,v$. For
$l=|u-v|$ this gives
\[
 l\le 2d'+7D+(1-2p)l+8\sqrt{sl}+2000t .
\]
Indeed the equal-time distance is unchanged by centering and the raw
drift through the varying times costs at most $(1-2p)l$, including
constant extension. The centered part uses \eqref{eq:var}. Since
$s/D\to0$, the final two terms are $o(D+l)$. First this gives $l=O_\eps(D)$,
because $8\sqrt{sl}\le\eps l+16s/\eps$ and $2p\ge2\eps$. Then those terms are at most $D$, proving
\eqref{eq:band}. Take $d'=0$ for equal north steps.
\end{proof}

Group the copies by a label $\mathcal J$ recording $X$ and the rows of the
actual path at the times when the primary path passes from one piece to the
next. These rows are within $D$ of
fixed selected coordinates. Thus for $W>W_0$ the number of labels
at fixed $X$ is
\begin{equation}\label{eq:labels}
 (D+2)^{O(1)}=2^{O(\LL)}.
\end{equation}
For $W\le W_0$ add the following data. Take the selected step intervals
of length at most $2b_3D$ whose absolute centered increment exceeds
$\gamma s/2$. Record the final step of an interval ending earliest,
delete all intervals containing it, and repeat. These step numbers
hit every interval in question. The intervals chosen are disjoint,
since each subsequent interval must start beyond the last recorded
step. For the first $j\le s/L$ choices, \eqref{eq:var} gives
\[
 j\gamma s/2< 8\sqrt{2b_3jsD}+2000jt .
\]
Thus $j=O_\eps(D/s)=O_\eps(\rho_0^{16})=o(s/L)$, so the procedure
terminates before $\lfloor s/L\rfloor$ choices. Record also, for each
recorded step of the selection, the vertex at which the actual path pauses
during this step. The number of
labels per $X$ in this case is $H^{O_\eps(\rho_0^{16})}=\HH^{o(1)}$
since $\rho_0^{16}L\le t/\sqrt{K_0}=o(\log\HH)$. In either case a
$D_1$-ball sees only $\HH^{o(1)}$ labels by \eqref{eq:assume}.

Write $X'$ for the set of underlying points of a group. We keep this set, the
orders on it and the label fixed. Later deletions change only the lists. If
the actual path is in row $j_0$ when the primary path enters a piece and in
row $j_1$ when it leaves, the rows of the piece are $j_0<r\le j_1$.
During north step $r$ of any such row the primary column $\iota_r$
is in the piece, since the primary and actual steps are serialized.

\subsection*{A product at one row}
Fix a group and row $r$ and a band $[k,l]$ of integer levels with
$0\le k<l\le A$ and $l-k\le b_1D$. Use edges $z\prec z'$ of $X'$
exchanging in row $r$ with both levels in the band. By \eqref{eq:sweep}
both event columns belong to the band. Apply \eqref{eq:band} at a
single point to compare its event vertex with the end of its north
step $r$, using the column coordinate. They differ in time and hence
in row by at most $b_2D$. The selected time differs from the actual time by at most $2D$ by Lemma
\ref{lem:band}, and another column of the band costs at most $b_1D$. So at any
attainment of the event vertex its selected time $v$ satisfies
\begin{equation}\label{eq:marktime}
 |v-(k'+r)|\le b_3D\qquad(k\le k'\le l).
\end{equation} Thus there are only
$(D+2)^{O_\eps(1)}$ possible pairs of event vertices. At a tie the
component limits for the two sides are
\begin{equation}\label{eq:limits}
 (x_z,z_z)\le(l-1,U-r)=:L_*,\qquad
 (w_{z'},v_{z'})\le(A-k-1,r-1)=:R_* .
\end{equation}
Here $z_z$ denotes the cup rank at point $z$. This follows from
\eqref{eq:sweep} and $w\le A-x,\ v\le y$.
Let $F_L,F_R$ be $q$ times the first plus $p$ times the second
component of $L_*,R_*$ respectively, $F'_i=\lceil F_i\rceil$, and
$D_*=F'_L+F'_R-\Theta$. Then
\begin{equation}\label{eq:budgetwidth}
 F_L+F_R=qA+pU+q(l-k)-2q-p,\qquad 0\le D_*=O_\eps(D).
\end{equation}
For the lower bound use \eqref{eq:actual}, $qa+pc\ge C_0+\gamma s$ and
$l-k\ge1$, which give $D_*\ge\gamma s-b-4>0$. For the upper bound use \eqref{eq:join}, $E(X)\le D$
and the band width.

\begin{lemma}[Weighted rectangle lemma after \HSSauthors, Lemma 7.1]\label{lem:rect}
Suppose $B_L\prec B_R$ are nonempty subsets of $X'$ with all cross
edges as above. There are integer budgets
\begin{equation}\label{eq:budgets}
 T_L+T_R=\Theta,\qquad F'_i-D_*\le T_i\le F'_i\quad(i=L,R)
\end{equation}
such that for every nonempty list on either side $i$ there is a bound
of that side and budget covering a fraction at least
$(D+2)^{-O_\eps(1)}$ of the list. Its carrier is on that side, and
at every covered point its mark has a realization to some point of the whole
opposite set $B_R$ or $B_L$.
\end{lemma}
\begin{proof}
Color the cross edges of the whole product by their ordered pair of event
vertices, with $c_*$ colors. First take arbitrary nonempty lists on the two sides. In the
array of occurrences on these lists choose a color $(M,N')$ occupying
at least $1/c_*$ of the entries and call it red. Order rows incident
to red by $O_M$ and columns incident to red by $O_{N'}$, breaking ties
and placing unused rows and columns last. In each row and column form
the span from the first to last red entry if present.

An entry in both spans must be red. Indeed, for a nonred $xy$ between
red $xy_1,xy_2$ in its row, the column of $y$ contains a red entry, so $y$ visits
$N'$. With $y_1<_{O_{N'}}y<_{O_{N'}}y_2$, the comparison following
\eqref{eq:order} puts $y$ below the tie $xy_1$ and above $xy_2$.
As $x\prec y$, the pair $xy$ has not yet exchanged at $xy_1$ and has exchanged
at $xy_2$. This gives $\theta_{xy_1}>\theta_{xy}>\theta_{xy_2}$,
forcing $x$ to attain $M$ there by monotonicity. For red entries
$x_1y,x_2y$ bracketing the column, $x$ is below the first tie and
above the second, so $xy$ has exchanged at $x_1y$ and not yet at $x_2y$. Thus
$\theta_{x_1y}<\theta_{xy}<\theta_{x_2y}$,
forcing $y$ to attain $N'$ there. This is a contradiction. Copies
of identical points have identical colors against any opposite entry.

Cut the rows into $8c_*$ blocks of consecutive rows that are as equal in size as possible, and
do the same with the columns. Blocks may be empty. Retain red entries for which the
whole column block lies in the row span and the whole row block lies
in the column span. In a row of length $m'$ at most two partially
covered blocks cost entries, each at most
$\lceil m'/(8c_*)\rceil-1<m'/(8c_*)$. The column losses have the
same bound. At least $1/(2c_*)$ of the array survives. In one block
pair there are surviving entries of mass at least $1/(128c_*^3)$
relative to the whole array. Keep their incident rows and columns.
Each side keeps at least this fraction and all cross entries lie in
both spans, giving a red product.

Let $x$ be any point in the left support of the red product and $y$ any
point in its right support. We call them the outer points. Within the left support take a longest
before-cap and a longest after-cup both \emph{starting} at $x$, relative to
$M$. In the right support take a longest after-cap and a longest
before-cup both \emph{ending} at $y$, relative to $N'$. Connect the
last left cap vertex to the first right cap vertex, and use a possibly
different bridge for the cups. Both bridges are red, so they realize the
indicated marks at both ends. At the cap bridge any incoming edge is steeper
and any outgoing edge has smaller slope, by the attainment test.
At the cup bridge the inequalities reverse. This uses the very event
of each bridge, which need not be the evaluation event. At these events
the lengths on the left are bounded by the ending ranks at their last
vertices, and those on the right by the starting ranks at their first
vertices. Thus \eqref{eq:limits} bounds the respective pairs.

Let $a_L$ be the maximum of the weighted sum of the two lengths over all
points $x$ of the left support, and $a_R$ the maximum over all points $y$ of the
right support. The maximizing points can be chosen
independently, and the two resulting chains have common endpoints.
The bridges add weight $q+p=1$. Lemma \ref{lem:join} gives
\[
 a_i\le F_i,\qquad a_L+a_R+1\le C_0 .
\]
Consequently $\lceil a_L\rceil+\lceil a_R\rceil\le\Theta$.
By \eqref{eq:budgetwidth} we can choose integers
$\lceil a_i\rceil\le T_i\le F'_i$ of total $\Theta$, necessarily
satisfying \eqref{eq:budgets}. At each point increase the integral
length entries within the component limits while the budget permits
a unit increase. Unless both limits have been reached, unused budget
is less than one. In either case the weighted deficit from the
component limits is at most $D_*+1$. There are at most
\[
 K_*=\big(1+\lceil(D_*+1)/\eps\rceil\big)^2
\]
possible entry pairs on each side, with no dependence on any
denominator of $p$. Keep a most frequent pair per side, counting
occurrences. Every before-cap in the retained left carrier starts
at a retained point, and the first entry there bounds its length. This entry is
the same at all retained points, so by Lemma \ref{lem:split} it also bounds the
ending rank at every retained point. The second entry works for after-cups in the
same way. On the right use the final points of after-caps and
before-cups. Realizations still use the opposite red support.
Thus each list has coverage at least $\omega_*=(128c_*^3 K_*)^{-1}$.

To fix the budgets before the lists are
specified, give each nonempty list on side $i$ a number, the least
integer in the interval of \eqref{eq:budgets} that works
on this list with coverage $\omega_*$ and the realization
requirement, or $F'_i+1$ if none does. On each side choose a list
maximizing this number, possible because its range is finite.
Apply the two-list argument to those two lists. It gives budgets at least as
large as the two numbers, so neither number is $F'_i+1$. These budgets
work for all lists, since increasing the budget preserves a valid
bound. This proves the assertion.
\end{proof}

\subsection*{Lists and requests}
We implement the construction of \HSSauthors\ (\S7) with these integer
budgets. In a group $\mathcal J$ at row $r$ let $j_*(z)$ be the deepest
available ordinary index at $\iota_r(z)$. Depth zero guarantees its
existence. Set
\begin{equation}\label{eq:Cr}
 C_r(z)=X'\cap I_{j_*(z)}(z)\cap
 \{x:k_r(x)=k_r(z),\ \iota_r(x)=\iota_r(z)\}.
\end{equation}
This set of points contains the point of the copy, though its cell
can depend on the copy.

Specify the sending side $\sigma\in\{\lefts,\rights\}$ in the initial
order and its level $k$. The receiver has the opposite side with sign
$\alpha$ from \eqref{eq:slacks}. With a left sender the receiver is on the right, so $\alpha=-1$ and the receiver
levels are above $k$. With a right sender the receiver is on the left, so
$\alpha=1$ and the receiver levels are below $k$. For a left sender take
$(<_1,<_2)=(\pi^X_{r-1},\pi^X_r)$ on $X'$ and for a right sender
$(<_1,<_2)=(\pi^X_r,\pi^X_{r-1})$. A sender $y$ and receiver $z$ exchange
in the indicated direction precisely if $y<_1z$ and $z<_2y$.
Take the integer band of $j\in[0,A]$ with $0\le\alpha(k-j)\le b_1D$,
omitting width zero. Denote the points of $X'$ with levels in the band
by $B_k$. For each distinct $G=C_r(y)$ at level $k$ form
\begin{equation}\label{eq:YG}
 Y_G=\{z\in B_k:G<_1 z,\ z<_2 G\},
\end{equation}
where inequalities of sets apply to every pair. All points of $G$
exchange with all those of $Y_G$ in this row. As each pair exchanges
once, $G\prec Y_G$ for a left sender and $Y_G\prec G$ for a right
sender. When $Y_G$ is nonempty fix complementary budgets $S_G,T_G$
on $G,Y_G$ respectively by Lemma \ref{lem:rect}.

For a fixed receiving budget $T$ and level $j\ne k$ in the band,
the traces of the sets $Y_G$ with $T_G=T$ on level $j$ are intervals
in its common order, since \eqref{eq:sweep} prevents equal-level
exchanges. Starting at the first uncovered point of their union,
choose a containing interval extending farthest right and save its
uncovered suffix $I'$. Repeat. An original interval meets at most
two of these suffixes. For if it meets a second one, it contains the point where this suffix starts, and the interval
chosen there reaches at least as far.
For each suffix define
\begin{equation}\label{eq:index}
 e=(\mathcal J,\sigma,r,k,j,T,I'),\qquad
 P_e=\operatorname{span}_{<_1} I'\ \cap\ \operatorname{span}_{<_2} I',
\end{equation}
taking closed spans in all of $X'$. They can contain points
outside level $j$. For two suffixes with the same other data they are disjoint, because one of the suffixes lies entirely before the
other in both orders. If $G_e$ furnished the suffix, every
point of $P_e$ is after $G_e$ in $<_1$ and before it in $<_2$, so
\begin{equation}\label{eq:Pe}
 \alpha(k-k_r(z))>0\quad(z\in P_e),\qquad P_e\cap B_k\subseteq Y_{G_e}.
\end{equation}
A copy $y$ at sending level $k$ in this group sends to $e$ if
$G=C_r(y)$ has $T_G=T$ and $Y_G$ meets $I'$. Such $P_e$ cover $Y_G$
with at most two per level, in total $O_\eps(D+1)$ for the row and
direction. Though $G_e$ can differ from $G$, both have the receiving budget $T$. For $G$ this is part of the definition, and for
$G_e$ it holds because $I'$ was constructed for this $T$, which is recorded in $e$.

For each $G$ with nonempty $Y_G$ take the sending list of copies
with $C_r(y)=G$. For each $e$ take the receiving list of copies $z$
of the group in $B_k$ with $C_r(z)\subseteq P_e$. These lists are
supported on $G$ and $Y_{G_e}$ respectively by \eqref{eq:Pe}.
Use Lemma \ref{lem:rect} on each nonempty list with its fixed budget,
repeating on the remaining occurrences until the uncovered proportion
is at most $2^{-D}$. At most $\lceil D/\omega_*\rceil=(D+2)^{O_\eps(1)}$
bounds are needed on a list since $1-\omega_*\le2^{-\omega_*}$.
At each covered occurrence fix the first covering bound and request
its comparison at $j_*$ there.

For the request count fix the available index and cell. Once
$\mathcal J,r,k_r(z),\iota_r(z)$ are given, $C_r(z)$ is fixed at
this cell, determining the sending set. On receiving, at most one
$P_e$ for any given $\sigma,k,j,T$ contains this nonempty set.
All numerical data have $H^{O_\eps(1)}$ choices, by
\eqref{eq:budgetwidth}, \eqref{eq:budgets} and \eqref{eq:asym}.
There are $H^{O_\eps(1)}$ bounds per list and a $1000t$-ball meets
$\HH^{o(1)}$ labels. Hence the number of requested families per
cell and ball is $\HH^{o(1)}\le\HH$. Apply Lemma \ref{lem:primary} anew with
empty requests outside this system. Discard every copy failing any
request or uncovered on any of its lists. The number of lists can be large, but each copy lies on only
$H^{O_\eps(1)}$ of them, so we add up the uncovered occurrences by copies. Including the first round
the total loss from $I$ is at most
\begin{equation}\label{eq:loss}
 H^{O_\eps(1)}2^{-D}|I|+2\HH^{-2}|\Om_0|=o(|I|)
\end{equation}
by \eqref{eq:assume} and \eqref{eq:asym}. Denote the survivors by
$\Om$. We have $|\Om|/|\Om_0|\ge\HH^{-o(1)}$. Keep all carriers,
lists and choices of bounds fixed henceforth, also when repeating
surviving copies.

\subsection*{Success in both directions}
For each index $e$ allow any sublist $N_e$ of copies of its label
with point in $P_e$, possibly after repetitions. A pair of distinct
points of a group exchanging at row $r$ is in band if the two levels
differ by at most $b_1D$. An exchange in band succeeds from $y$ to $z$
if for some index in this row and direction
\begin{equation}\label{eq:success}
 y\text{ sends to }e,\qquad C_r(z)\subseteq P_e,\qquad z\notin N_e.
\end{equation}
The band condition is necessary here, since $P_e$ can contain points outside
$B_k$. With the level ordering in \eqref{eq:sweep} it puts $z$ in $B_k$, so these
copies have compared complementary bounds. A double success is an exchange that
succeeds in both directions, possibly with different indices and different
realizations.

\begin{lemma}[\HSSauthors, common vertex observation and Lemma 7.2, adapted]\label{lem:success}
If both actual paths in a success visit $M_*=(x_*,y_*)$, then the receiving mark comes strictly before $M_*$ if $r\le y_*$, and strictly after $M_*$ if $r>y_*$. If all paths in $X'$ visit $M_*$ the same holds for the
sending mark.

Take two nonempty lists of survivors of one group and fix which supplies
the initially earlier point. If the rare sets of a piece and all $N_e$
of that piece have density at most $\xi$ in each list, then the following holds. Consider the pairs of the product that
exchange in this orientation, in this piece and in band. Those among them for which at least one direction does not
succeed make up a fraction of at most $24H^4\xi$ of the whole product.
\end{lemma}
\begin{proof}
The sender level $k$ is at most $x_*$ if $r\le y_*$ and at least
$x_*$ otherwise. A realizing edge of the receiver may use a different
sender but it has the same level $k$. By \eqref{eq:sweep} the receiving
mark has column $<k$ and row $\ge r$ if it is a left mark, and column $>k$ and row $<r$ if it is a right mark. When $r\le y_*$ this forces a strict inequality
below $x_*$ or $y_*$, respectively. When $r>y_*$ it forces one above
$y_*$ or $x_*$. The path visits both vertices, proving the order.
For the sending mark take its own realizing edge. When all paths visit $M_*$, its ends do, so their event vertices lie on the same strict side
of $M_*$. By \eqref{eq:sweep} the right event row is $<r$ and the left row
$\ge r$, which determines the side.

For the fraction bound fix a row in the piece. Let $I'$ be any
intersection of one interval in each row order on $X'$. We first
cover all copies $z$ in $I'$ with $C_r(z)\not\subseteq I'$ by at
most $4H^2$ rare sets. Fix the paused primary column $\iota_r=i$. Consider the points of $X'$ with this
column. By \eqref{eq:iota} those of them that lie in $I'$ form an interval of the primary order on these points.
Take the span of this interval in the whole order $\sigma_i^P$. It contains no
other points of $X'$ with this column. At each such $z$ the shallowest cell
contained in the span exists by singleton depth. Its index must be
excluded. Otherwise the deepest available cell at $z$ is inside
the span, which gives $C_r(z)\subseteq I'$ by restriction to $X'$
and $\iota_r=i$. At depth zero there is at most one such cell. At positive depth the parent of such a
cell is not contained in the span, so it crosses an endpoint of the span, and only one of its children can lie
inside. So there are at most two at each depth. The count follows from at most $H$ primary columns
and $h_0+1\le2H$ depths, all these columns belonging to the piece.

For fixed receiver $z$ apply the cover on the sender list to
$\{x:x<_1z,\ z<_2x\}$. Apart from a loss of $4H^2\xi$, an in-band
sender $y$ exchanging as specified then has $z\in Y_{C_r(y)}$.
For fixed $y$ use the cover on the receiver list for each of at most
$2H$ sets $P_e$ covering this $Y_{C_r(y)}$, also allowing loss for
each $N_e$. Averaged over receivers and senders, both losses are fractions of the whole
product. Sum over at most $H$ rows and two sending directions.
The bound is $2H(4H^2+2H(4H^2+1))\xi\le24H^4\xi$.
\end{proof}

We record the precise use of Lemma \ref{lem:walk}, following \HSSauthors{}
(7.6)--(7.7). Within a group take two matched lists. For each piece $i$ both lists have an original partition, and the reference $Z_i$ is constant on every part. Let $Z_z^\circ$ be a member reference independent of
piece. Require, for each member and each matched pair $z,y$,
\begin{equation}\label{eq:reference}
\begin{aligned}
 \norm{Z_z^\circ-J_{V_z}}&\le D,&
 \norm{Z_z^\circ-Z_i(z)}&\le R/2,\\
 \norm{Z_z^\circ-Z_y^\circ}&\le R,&
 10(N_0+1)R&\le D .
\end{aligned}
\end{equation}
Additional partitions for piece $i$ have each part in a $Z_i$-ball
of radius $R$. Within a part the member references differ by at
most $3R$. So a move changes the reference by at most $3R$ on its own list
and by at most $5R$ on the other list, by passing through the partners. Allowing one last
change of list, every pair in the product of Lemma \ref{lem:walk}
satisfies
\begin{equation}\label{eq:near}
 \norm{Z_z^\circ-Z_y^\circ}\le10(N_0+1)R.
\end{equation}
Consequently selected heights are within $3D$, so all exchanges there
are in band by Lemma \ref{lem:band}.

We also count the sets $N_e$ of a piece among its rare sets. An original part is
good if each rare set of its piece, including the earlier ones, has density at most $\xi_0=\HH^{-1}$ in it. Suppose for each piece only an
$o(1)$ fraction are in bad parts. Thus any first-list original
partition can be $F_*$ by point rarity. Use original sending partitions.
Suppose that for each case nonexceptional senders are in good parts
and at nonexceptional receivers each rare density in the relevant
receiving part is at most $\xi_0^{1/4}$. The product from Lemma \ref{lem:walk} contains a nonexceptional pair that exchanges in the interval given by
that lemma. This one pair shows that both entire parts meet these density
bounds. Lemma \ref{lem:success}, applied to the whole product, removes at most
$24H^4\xi_0^{1/4}=o(1)$ of it. We obtain a positive fraction bounded away from zero
of nonexceptional double successes in that case and interval satisfying
\eqref{eq:near}.

\begin{lemma}[Small $W$ obstruction after \HSSauthors, \S7]\label{lem:small}
Under \eqref{eq:assume} one has $W>W_0$.
\end{lemma}
\begin{proof}
If $W\le W_0$, take $N_e=\varnothing$ and partition $\Om$ in piece
$i$ by $(W_i,\mathcal J)$. Given $W_i$, there are $\HH^{o(1)}$
labels since the selected words are within $1000t$ of it. By
\eqref{eq:restrict} and \eqref{eq:loss} the mass in bad parts is at
most $\HH^{-4+o(1)}/\xi_0=o(1)$. Average the sum over the at most
three pieces to find a group where this holds simultaneously.
Match it identically to itself. Use $Z_i=J_{W_i}$, $Z_z^\circ=J_{V_z}$,
$R=2000t$. Formula \eqref{eq:reference} holds by \eqref{eq:Wi} and
$10(N_0+1)R=o(s)$. Use one range and interval per nonempty piece,
original parts at both ends, left receiver, and exempt bad parts.
The preceding argument gives a double success $z\prec y$ with selected
heights at distance $o(s)$.

Use the complementary bounds for the left receiver, with selected
times $u,w$ on left and right. Let $j$ be a recorded step number
in the label. The actual path of each copy of the group pauses at the same
recorded vertex during step $j$ of its own selection.
By Lemma \ref{lem:success} both marks are on the same strict side of this
vertex, so both times are $<j$ or both are $\ge j$. Thus the step interval between these times
contains no recorded step and by \eqref{eq:marktime} has length at
most $2b_3D$. Its centered increment on $y$ is at most $\gamma s/2$
in absolute value. Equation \eqref{eq:diff} gives the contradiction
\[
 2\gamma s-6-4b\le J_{V_y}(w)-J_{V_z}(u)\le\gamma s/2+o(s).
\]
\end{proof}

We henceforth have \eqref{eq:labels}. Attach to each $e$ the test at
$u_e=k+r\le S(X)\le n+D$ with receiver parameters $\alpha,\beta$,
\begin{equation}\label{eq:test}
 \alpha J_V(u_e)\le\tau_e,\qquad \tau_e=2T-\beta+D_2 .
\end{equation}
For each surviving sender $y$ to $e$ and each surviving member $z$
of the receiving list, respectively, we have
\begin{equation}\label{eq:testineq}
 \tau_e-\alpha J_{V_y}(u_e)\le 2D_2,\qquad
 0\le\Delta_z\le\tau_e-\alpha J_{V_z}(u_e).
\end{equation}
Indeed, moving from either mark to $u_e$ costs, including $2b$,
at most $8\sqrt{b_3sD}+2000t+2b=o(D_2)$ by \eqref{eq:var} and
\eqref{eq:marktime}, since $\sqrt{sD}=D_2/\rho$. The receiver estimate
follows from \eqref{eq:id}. On the sending side use sign $-\alpha$, budget $\Theta-T$ and offset
$2(qa+pc)-\beta$. At the mark \eqref{eq:id} reads
$-\alpha J_{V_y}+\Delta=2(\Theta-T)-2(qa+pc)+\beta+2b$ with $\Delta\ge0$.
After the move to $u_e$ this gives
$\alpha J_{V_y}(u_e)\ge2T-\beta+2(qa+pc-\Theta)-D_2$,
which suffices because $qa+pc\ge\Theta$. The two inequalities hold separately even if the
copies do not exchange with each other.

\section{Perturbing the words and counting tests}\label{sec:perturb}
The construction in this section is adapted from \HSSauthors\ (\S8).
We distinguish two measures. The actual list, enlarged by independent
choices of auxiliary data, always has counting measure. In a second
space allowing every binary word we give the word its Bernoulli mass
\eqref{eq:prob} and use counting measure on the auxiliary data.
This second measure makes neighboring block counts comparable even
when the east proportion is far from $1/2$.

\subsection*{Knots and records}
We write $A_0$ for the largest power of two with $A_0\le\eps D_1/100$, and we set
\begin{equation}\label{eq:grid}
 g=\lfloor\sqrt W\rfloor,\qquad B_0=2^g,\qquad Q=A_0^7,\qquad
 \G=\{l/B_0:l\in\mathbb Z,\ |l|\le B_0\}.
\end{equation}
We have $2B_0\mid A_0$, $D=o(Q)$ and
\begin{equation}\label{eq:room}
 (N_0+1)B_0D_2/A_0\le 200(N_0+1)/(\eps\rho^2)=o(1),
\end{equation}
since $B_0\le\rho$ and $A_0>\eps s\rho^{12}/200$.
The integer times in $[jQ,(j+1)Q)$ form time group $j$, $j\ge0$.
Set $h_*=\lfloor n/Q\rfloor$, $\mathcal K=\{1,\ldots,h_*-1\}$
(empty if $h_*\le1$). For $x\in\G^{\mathcal K}$ use $x_j=0$ elsewhere
and define the piecewise linear function
\begin{equation}\label{eq:psi}
 \Psi_x((j+v)Q)=A_0((1-v)x_j+vx_{j+1}),\qquad 0\le v\le1 .
\end{equation}
It vanishes from time $h_*Q$ on.
A time group is interior if $j,j+1\in\mathcal K$. Each complete interval $j$
of $Q$ steps, numbered $jQ+1$ through $(j+1)Q$ for $0\le j<h_*$,
is divided into $A_0/(2B_0)$ blocks of length $M_*=2B_0 A_0^6$.
Let $\Pi$ be the choices $\varpi$ of one linear order of positions
in each block. The enlarged list is
\begin{equation}\label{eq:prod}
 \TO=\Om\times\G^{\mathcal K}\times\Pi .
\end{equation}
We count an empty product as one choice. For a member $z=(\omega,x,\varpi)$
the same knots and orders are used in all pieces.

Fix a piece $i$. In each block of $W_i$ list the east positions
followed by the north positions, preserving $\varpi$ within each
letter class. If $k'$ is the east count in a block in interval $j$,
record this ordered list and the integer
\begin{equation}\label{eq:splitblock}
 z'=k'-B_0(x_{j+1}-x_j).
\end{equation}
Store these integers in each interval as the first one and all
differences from it. Complete the record $c_i$ with the unchanged
tail of $W_i$ after $h_*Q$. We call $c_i$ the full record. Given $x$ it
recovers $k'$ in each block and hence $W_i$. Without $x$ it defines another
word with the same tail, whose east positions in each block are the first $z'$
of the ordered list. Write $Z_i$ for the centered height of this word, read in
the order of time and not of the list. It is a function of $c_i$ alone.

\begin{lemma}[Weighted records after \HSSauthors, \S8]\label{lem:record}
All actual splits are valid. With $Z_z^\circ=J_{V_z}-\Psi_{x(z)}$
we have
\begin{equation}\label{eq:pert}
 \norm{Z_z^\circ-Z_i(z)}\le1000t+4B_0\le D_2 .
\end{equation}
In the ambient space
$\DD=\{\mathrm E,\mathrm N\}^n\times\G^{\mathcal K}\times\Pi$,
give a triple weight $\wt=\PP(\text{word})$. Use the same record
rule with the word in place of $W_i$. Let $C'$ be the class of all triples in $\DD$ with a given full record that
occurs on $\TO$. All knot vectors occur in $C'$.
With all but two knots fixed, any fraction $\xi$ of the grid of these two has
conditional weight fraction in $C'$ between $\xi/2$ and $2\xi$.
\end{lemma}
\begin{proof}
By \eqref{eq:var} and \eqref{eq:Wi},
\[
 |2k'-2pM_*|\le8\sqrt{sM_*}+4000t,\qquad
 |z'-pM_*|\le M_*/A_0^2.
\]
Indeed $|z'-k'|\le2B_0$, $s\le A_0$ for large $\Lambda$, and
$\sqrt{sM_*}+t+B_0=o(M_*/A_0^2)$. Since $p,q\ge\eps$, the split
is valid. The block increment of $J_{W_i}-Z_i$ is $2(k'-z')$,
equal to the increment of $\Psi_x$. These functions agree at the
block ends and vanish on the tail. Within a block the two east sets
are nested, so the difference of heights varies monotonically by
at most $4B_0$. Linear interpolation stays between the same endpoints.
This proves \eqref{eq:pert} by \eqref{eq:Wi}.

In an ambient class of a represented record, the counts recovered
with any $x$ satisfy $|k'-pM_*|\le2M_*/A_0^2$, so are all valid.
The word is determined, and each interleaving of the two ordered
sublists in a block yields one possible order $\varpi$ there.
The weight at fixed $x$ is consequently
\begin{equation}\label{eq:blockmass}
 \PP(\text{fixed tail})\prod_{\text{blocks}}
             \binom{M_*}{k'}p^{k'}q^{M_*-k'}.
\end{equation}
The ratio of consecutive factors in one block is
$(M_*-k')p/((k'+1)q)$. In the indicated range this and its reciprocal
are at most $1+O_\eps(A_0^{-2})$, by subtracting numerator from
denominator and using $p,q\ge\eps$. One changed knot affects at most
$A_0/B_0$ blocks and changes each count by at most $2B_0$. Two
successive changes thus compare weights by a factor at most
$(1+O_\eps(A_0^{-2}))^{4A_0}<2$. The asserted conditional bounds
follow by summing. We need this only in the ambient space.
\end{proof}

The word mass is in fact constant on the class $C'$ of Lemma
\ref{lem:record}. Indeed the tail is
fixed, and with $A_0/(2B_0)$ blocks per interval the corrections $k'-z'$ in
\eqref{eq:splitblock} add up to $(A_0/2)(x_{h_*}-x_0)=0$. So
the weights cancel inside a record. We use them because they make each factor
of \eqref{eq:blockmass} nearly constant in $k'$, and to compare different records in
the proof of Lemma \ref{lem:charge}.

\subsection*{Which tests are listed}
For $e$ of piece $i$ a reference $Z$ matches when
\begin{equation}\label{eq:match}
 |\tau_e-\alpha Z(u_e)|\le6A_0/5.
\end{equation}
A member is eligible if its label is that of $e$ and its point is
in $P_e$. Now fix $N_e$ as the eligible members in the full $c_i$
classes of $\TO$ where the eligible fraction is at most $\HH^{-2}$.
All indices remain available for \eqref{eq:success}. For listing
consider only indices having some sender $y$ on $\TO$ whose reference
$Z_i(y)$ matches.

For time group $j$ of $u_e$, if interior, erase the first stored
integer of each of intervals $j-1,j,j+1$ but keep all differences.
For a noninterior group erase nothing. This gives a coarse record
with at most $(M_*+1)^3$ full refinements on the actual list. With
$\omega,\varpi$ fixed, changing the two knots of an interior group
preserves this coarse record. In each affected interval all the
integers in \eqref{eq:splitblock} change by the same amount.
An index under consideration is a candidate in a coarse class when
at least one full refinement there has eligible fraction $>\HH^{-2}$.
It need not be the member's own full class.
At each member list in fixed order the candidates for which it is
eligible and its $Z_i$ matches. A member of $N_e$ can therefore still
list $e$. We also speak of the listed tests \eqref{eq:test}.

\begin{lemma}[Listed bounds after \HSSauthors, (8.2)--(8.3)]\label{lem:listed}
At any member $z$ listing $e$, the point is in $B_k$. Except on a
fraction at most $H^{-8}$ of $\TO$, for all its listed indices one
has $C_r(z)\subseteq P_e$, and the fixed receiving bounds exist
and are $d$-tight. For each fixed full record of piece $i$ there
are at most $2^{O_\eps(s)}$ possible lists for that piece.
\end{lemma}
\begin{proof}
Take a matching sender $y$. By \eqref{eq:pert} and \eqref{eq:match}
the selected heights of $z,y$ at $u_e$ are both within
$6A_0/5+A_0+D_2$ of $\alpha\tau_e$. Their difference is less than
$3D$, and $u_e=t_r(y)$. Thus Lemma \ref{lem:band} and the strict
inequality in \eqref{eq:Pe} put $z$ in $B_k$. Under containment
the copy belongs to the receiving list. Hence
\begin{equation}\label{eq:listed}
 0\le\Delta_z\le \tau_e-\alpha J_{V_z}(u_e)
 \le 6A_0/5+A_0+D_2<2\eps d
\end{equation}
by \eqref{eq:testineq} and the choice of $A_0$, proving tightness.

First fix the piece, a full record and numerical data $\sigma,r,k,j',T$, with $j'$
the suffix level. The number $k+r$ determines the time group and hence which parts
of this record are erased in the coarse record. The eligible
sets at these data are disjoint even across labels. At most $\HH^2$ indices
have eligible fraction above
$\HH^{-2}$ per full class, so at most $(M_*+1)^3\HH^2$ are candidates
per coarse class at these data. Summing over the data, a full record permits
at most
$H^{O_\eps(1)}\HH^2$ indices in total, since $M_*$ and all numerical
ranges are polynomial in $H$. For each such index the boundary
cover in Lemma \ref{lem:success} uses at most $4H^2$ earlier rare
sets to cover eligible containment failures. Apply
\eqref{eq:restrict} to the actual full records, using \eqref{eq:loss}.
Summing over all pieces gives exceptional fraction at most
\[
 H^{O_\eps(1)}\HH^2\HH^{-4+o(1)}<H^{-8}.
\]
For a fixed full record any nonempty list specifies a label by any
one of its entries, with at most $H^{O_\eps(1)}\HH^2$ choices.
Given the label, candidacy and matching are determined for the
record. Membership in the two intervals defining each $P_e$ therefore
determines the list. All these intervals come from one sweep, giving
polynomially many patterns in the number of indices by
Lemma \ref{lem:patterns}. Including the empty list, this is
$2^{O_\eps(s)}$ by \eqref{eq:asym}.
\end{proof}

Call the members with any listed containment failure exceptional.
At all other members we treat the pieces together. We call a time group occupied at a member if the member lists a test whose time
$u_e$ lies in the group. Its charge is $g$ if some listed test of the group has
slack $\tau_e-\alpha J_V(u_e)\le A_0/B_0$ at this member, and one otherwise. An unoccupied
group has charge zero.

\begin{lemma}[Weighted counting after \HSSauthors, Lemma 8.1]\label{lem:charge}
For a constant $C=C_\eps$, at least $9|\TO|/10$ members are
nonexceptional, have only $d$-tight listed bounds, and have total
charge at most $Cs$.
\end{lemma}
\begin{proof}
At most four noninterior groups meet $[0,n+D]$, since $D<Q$ and
only the first and last complete interval can fail to be interior
among complete intervals. Their cost is at most $4g=O(s)$.
Fix a piece $i$, sign $\alpha$ and parity of the interior group index.
The corresponding knot pairs are disjoint. Use only the listed tests of this
piece, sign and parity for now. At a member write $m'$ for the number of
groups that they occupy, $h'$ for the
number of these groups in the corner $\alpha x_j,\alpha x_{j+1}\ge1/2$,
and $f$ for the number of these groups having such a test with
$\tau_e-\alpha Z_i(u_e)\le A_0/4$.

\smallskip\noindent\emph{Reflection on the actual list.}
In a corner $\alpha\Psi_x(u_e)\ge A_0/2$. At a nonexceptional member
choose a listed test of the group. By \eqref{eq:pert},
\eqref{eq:match} and \eqref{eq:listed} its actual slack lies between
zero and $7A_0/10+D_2$. Send
\begin{equation}\label{eq:reflection}
 (x_j,x_{j+1})\longmapsto(-x_j,-x_{j+1})
\end{equation}
with $\omega,\varpi$ fixed. The selection and eligibility persist,
as do the coarse record and the global existence of a matching sender.
Thus the chosen test remains a candidate, with the same thick refinement, even
if the image lies in $N_e$. In the reflected corner
$\alpha\Psi$ lies in $[-A_0,-A_0/2]$. By \eqref{eq:pert} the slack
against the new $Z_i$ is between $-A_0-D_2$ and $A_0/5+2D_2$, hence
in $[-6A_0/5,A_0/4]$. It still matches and is listed. So the reflected group is counted in $f$, except when the image is exceptional. Keeping
the group number makes \eqref{eq:reflection} injective on these
member-group pairs. Each exceptional image accounts for at most $n$
groups. Thus, summing over nonexceptional actual members,
\begin{equation}\label{eq:reflect}
 \sum h'\le\sum f+nH^{-8}|\TO|.
\end{equation}

\smallskip\noindent\emph{An exponential estimate on ambient words.}
Fix a represented record $c_i$ and one possible list there. In the
ambient record class $C'$ impose that list's tests of our chosen
sign and parity on every triple, whatever its own list would be. The values $m',f$ are fixed, while
$h'$ depends on the knots. A triple passes when every imposed test
satisfies
\begin{equation}\label{eq:pass}
 \alpha(Z_i(u_e)+\Psi_x(u_e))\le\tau_e+D_2 .
\end{equation}
Each actual nonexceptional member with this list maps to a passing
triple $(W_i,x,\varpi)$ by \eqref{eq:pert} and \eqref{eq:listed}.
Call the right side minus the left side of \eqref{eq:pass} the new slack. It
exceeds the actual slack by between zero and $2D_2$.
Let $r'$ count occupied groups with some new slack at most
$A_0/B_0+2D_2$. This includes every group charged $g$ by one of
the imposed tests.

Condition on the other knots in $C'$. By Lemma \ref{lem:record} the
corner has weight fraction at least $(1/4)^2/2=1/32$. In a group
counted by $f$ this corner prevents passage, since $A_0/4+D_2<A_0/2$.
The fraction passing this group's tests and counted in $r'$ is at
most $4/B_0$. Indeed on the diagonal $x_{j+1}-x_j=v$ all tests give
upper bounds on $\alpha x_j$, by
$\Psi_x((j+\xi)Q)=A_0(x_j+\xi v)$. Passing puts
$\alpha x_j$ at or below the least of these bounds, and a small slack in even
one test puts it within $1/B_0+2D_2/A_0<2/B_0$ of the least bound. So at most
two grid points qualify per diagonal, however many tests the group has. With the factor
two from Lemma \ref{lem:record} the bound is
$4(4B_0+1)/(2B_0+1)^2<4/B_0$.

For an occupied group define $w_j=0$ if its tests fail and otherwise
\[
 w_j=1-2^{-8}\ind_{\text{corner}}+
          2^{g-16}\ind_{\text{group counted in }r'} .
\]
Its conditional mean, with the other knots fixed, is at most
$1-2^{-8}/32+2^{g-16}4/B_0=1-2^{-14}$, since a failure in the
corner also loses at least $2^{-8}$. For a group in $f$ the bound is
$1-1/32+2^{-14}\le1-2^{-6}$. All other factors are constant as these
two knots vary with the other knots fixed, since the record and list
are fixed and the pairs disjoint. Thus for a product $U'$ of other
factors, $\sum_{C'}\wt\,w_j U'\le a_j\sum_{C'}\wt\,U'$ with $a_j$
the corresponding bound. We remove the factors one after the other in this way, each time with
the original weights on $C'$. This gives
\[
 \frac{\sum_{C'}\wt\prod_j w_j}{\wt(C')}
 \le (1-2^{-6})^f(1-2^{-14})^{m'-f}
 \le 2^{-(m'+255f)/2^{14}} .
\]
There is no independence assumption on the conditional knot law.
For each passing triple the product is at least
\[
 (1-2^{-8})^{h'}2^{(g-16)r'}\ge2^{-h'/128+gr'/2}
\]
since $(1-2^{-8})^{128}\ge1/2$ and $g\ge32$. Combining and reducing
positive coefficients yields
\begin{equation}\label{eq:expsum}
 \sum_{\text{passing in }C'}\wt\,
 2^{(m'+gr'+128(f-h'))/2^{14}}\le\wt(C') .
\end{equation}

\smallskip\noindent\emph{Return to counting measure.}
A represented word $W_i$ has mass at least $2^{-B-\mu s-500R_0t}$
by \eqref{eq:Wi} and \eqref{eq:prob}, since the east count differs
by at most $500t$ from the selected count. The bound also holds when
$R_0=0$. So at fixed auxiliary data the number of actual members that map to one triple
$(W_i,x,\varpi)$ is at most
\begin{equation}\label{eq:fiber}
 2^{-B+\delta s+o(t)}|\Om_0|
 \le 2^{O_\eps(s)}|\Om|\,\PP(W_i)
\end{equation}
by \eqref{eq:Wi}, \eqref{eq:assume} and \eqref{eq:loss}.
Sum \eqref{eq:expsum} first over the at most $2^{O_\eps(s)}$ lists of one
record and then over the represented records, whose ambient classes are
disjoint. The word masses add up to one, so the entire ambient
weight equals $|\G^{\mathcal K}||\Pi|=|\TO|/|\Om|$. Thus
\eqref{eq:fiber} bounds the \emph{unweighted} sum of
$2^{(m'+gr'+128(f-h'))/2^{14}}$ over actual nonexceptional members
by $2^{O_\eps(s)}|\TO|$. The arithmetic-geometric mean inequality
and the exceptional fraction bound imply that the mean of
$m'+gr'+128(f-h')$ there is $O_\eps(s)$ from above. By
\eqref{eq:reflect} the mean of $m'+gr'$ is at most
$O_\eps(s)+O(nH^{-8})=O_\eps(s)$.

Sum over at most twelve choices of piece, sign and parity. Every
occupied interior group contributes to some $m'$ and every charge
$g$ there to some $gr'$. Including the boundary groups, the sum of
charges is at most $O_\eps(s)|\TO|$. Choose $C$ large enough that
at most $|\TO|/20$ nonexceptional members exceed $Cs$. Together
with Lemma \ref{lem:listed} this proves the lemma.
\end{proof}

\section{Cuts and alternating marks}\label{sec:cuts}
The members guaranteed by Lemma \ref{lem:charge} are called the members under
consideration. We keep $|\TO|$ as denominator. An incidence is such a member
with an index on its list, carrying the fixed receiving bound. Set $R=30D_2$,
so that $R/15=2D_2$, and keep the references in \eqref{eq:pert}.

We count in three different ways. The number $M$ in \eqref{eq:assume} counts
sets $X$ in a $D_1$-ball of selected heights. We also count the parts into
which a full record $c_i$ is divided, and there all knot vectors are allowed.
Finally we count bounds and labels in a $D_2$-ball of selected heights, and
there $X$ and the knot vector $x$ are fixed.

\begin{lemma}[Local tests after \HSSauthors, \S9]\label{lem:local}
If an exchange from $y$ to $z$ succeeds with $e$ in piece $i$ and
satisfies \eqref{eq:near}, then $Z_i(y)$ matches $e$ and $z$ lists $e$.
Every member outside $N_e$ that is eligible for $e$ and has $Z_i$ within $4R$
of $Z_i(z)$ also lists $e$.

At a member $z$ under consideration let $\cR(z)$ be the set of listed
rows. Let $j$ be an occupied time group. The integers from its smallest to its largest listed row, together with
the next $h_b=\lceil b_3D\rceil$ integers on either side, form an interval that we call $S_j(z)$. It contains fewer
than $2Q$ integers. The number of indices that $z$ lists, together with the indices to which $z$
itself sends on rows in $\cR(z)$, is at most
\begin{equation}\label{eq:local}
 O_\eps(sQ(D+1)^3)=O_\eps(D^{11})\le m,\qquad m=\lceil D^{12}\rceil .
\end{equation}
\end{lemma}
\begin{proof}
By \eqref{eq:testineq},
$\alpha J_{V_z}(u_e)\le\tau_e\le\alpha J_{V_y}(u_e)+2D_2$.
Each selected height at this time is within
$A_0+D_2+10(N_0+1)R$ of either reference $Z_i$ there, by
\eqref{eq:pert} and \eqref{eq:near}. Even adding $2D_2+4R$ the
bound is $A_0+o(A_0)<6A_0/5$ by \eqref{eq:room}. Thus both references
match, as do those in the stated neighborhood. Eligibility outside
$N_e$ makes the member's own full class certify candidacy. This uses
the full classes on $\TO$ even when later working on a restriction.

For a listed test, $|t_r(z)-u_e|\le b_1D$ by the band conclusion
of Lemma \ref{lem:listed}. Since $t_r(z)$ grows by at least one per
row, the extended interval has at most
$Q+2b_1D+2h_b+1<2Q$ integers. There are at most $Cs$ occupied
groups, giving $|\cR(z)|=O_\eps(sQ)$. At a row there are
$O_\eps(D+1)$ choices for the sending level near $k_r(z)$,
as many for the suffix level in that band, and as many for the
budget by \eqref{eq:budgets}. Disjointness in \eqref{eq:index}
leaves at most one index per numerical choice and direction.
The member sends to only $O_\eps(D+1)$ indices per row. This proves
\eqref{eq:local} since $s\le D$ and $Q\le D^7$.
\end{proof}

In this section a cut is an integer time on the actual path, from $0$ through
$S(X)$.
For order $\lefts\rights$ it requires left marks at or before this
time and right marks strictly after it. Order $\rights\lefts$ reverses
these roles. An incidence violates the cut if its mark fails the
requirement. For a family $\cA$ of incidences fix a set $X$, a whole knot vector $x$ and a
$D_2$-ball of selected heights. Count the distinct receiving bounds in $\cA$
at the members with these data, for all orders $\varpi$ together. Write
$\cB(\cA)$ for the maximum over $X$, $x$ and the center. Set
$\cB(\varnothing)=0$.
We seek families satisfying
\begin{equation}\label{eq:price}
 \cB(\cA)\le F|\cA|/|\TO|.
\end{equation}
The count on the left is subadditive, so disjoint unions of qualifying
families qualify.

\begin{lemma}[Cut violation after \HSSauthors, Lemma 9.2]\label{lem:cut}
If cuts in one order are prescribed at at least $|\TO|/5$ members
under consideration, there is a nonempty family satisfying
\eqref{eq:price} consisting entirely of incidences violating their
prescribed cuts, for all sufficiently large $\Lambda$.
\end{lemma}
\begin{proof}
Suppose the conclusion fails along a subsequence. Start with the
members having prescriptions. Write $M^*(z)=(x^*_z,y^*_z)$ for the
actual vertex at the cut.

\smallskip\noindent\emph{Pairing cut blocks.}
Partition nonnegative rows into blocks $[2Ql,2Q(l+1))$ of integers.
Use $L$ binary digits, most significant first, for the number of the
block containing $y_z^*$, called the cut block. This suffices since
$y_z^*<H\le2^L$. For each occupied group $j$ take every block with
number between $0$ and $2^L-1$ meeting $S_j(z)$ other than the
cut block. Give the group's charge to the first bit at which this
block differs from the cut block, once for each such block.
Lemma \ref{lem:local} allows at most two blocks per group. Thus total
bit charge is at most $2Cs$. In the number of the cut block we keep only the bits whose total charge is at least $g$. All other bits become blanks. The resulting
pattern specifies at most $2Cs/g$ bits.

Allow a pair of members with identical patterns and different cut
blocks if
\begin{equation}\label{eq:allow}
 \mathcal J(z)=\mathcal J(y),\qquad x(z)=x(y),\qquad
 \norm{J_{V_z}-J_{V_y}}\le2D_2 .
\end{equation}
At each bit in order choose a maximal disjoint collection of allowed
pairs of the still free members whose block numbers first differ at
that bit. The splitting bit is blank at both members of a pair.
Give both members the label $\mathcal J_1=(0,\mathcal J,I_0)$, where
$I_0$ consists of all rows of blocks with the common prefix preceding
this bit. Its halves specify two sides, according to the splitting
bit of the cut block. Such a label is called paired, and the two members of a pair are partners. Each
unmatched member receives the unmatched
label $\mathcal J_1=(1,\mathcal J,I_0,M^*)$ using just its cut block
for $I_0$. Many unmatched members may have the same label.

\smallskip\noindent\emph{Synchronizing knots across pairs.}
For a pair take as relevant the knots in
$\mathcal K\cap\{j-1,j,j+1,j+2\}$ for every group $j$ occupied at
either member. Mark the knots in $\mathcal K\cap\{j,j+1\}$ if that
group contributed to the splitting bit at that member. Use the unions
of these sets. There are at most $8Cs$ relevant knots and fewer than
$4g$ marked ones, since each splitting bit has charge below $g$.

Consider words with $L$ binary positions and one grid position per
knot. At a position of alphabet size $a'$ add $a'g$ distinguishable
blank symbols. Each unmatched member and each pair prescribes the entire bit pattern, where
a blank bit asks for any one of the blank symbols. Each pair also requires its
common knot values at marked positions and any blank symbol at the remaining
relevant positions. At all other knots it requires nothing. The same
requirements apply to its two members. Under independent uniform choices, a prescribed letter costs
a factor $1/(a'(g+1))$ and a blank costs $g/(g+1)$. With $q'=|\G|$,
every request therefore holds on at least the fraction
\begin{equation}\label{eq:blank}
 [2(g+1)]^{-2Cs/g}[q'(g+1)]^{-4g}(1+1/g)^{-L-8Cs}
 \ge 2^{-O_\eps(\LL)}
\end{equation}
of all words. In fact $\log q'=O(g)$, $\log(g+1)=O(\sqrt g)$,
$L\le s$ and $\log(1+1/g)=O(1/g)$, so the logarithmic cost is
$O_\eps(s/\sqrt g+g^2)=O_\eps(\LL)$. Choose a word by averaging
and retain the members it serves. This keeps at least the fraction
in \eqref{eq:blank} and keeps pairs intact. All retained patterns
agree. A knot marked in one retained pair and relevant to another
is marked in both with the same value, because a letter and a blank
are incompatible.

For fixed $X,x,\mathcal J$ and one $D_2$-ball of selected heights,
consider the retained pairs with a member meeting these conditions. Those
splitting at a given bit have the same preceding prefix. Otherwise two
such members from pairs with different prefixes, whose partners may lie outside
the ball, were free at the earlier first difference and eligible for pairing by
\eqref{eq:allow}. They both survived that stage unmatched, contradicting
maximality.
Likewise the unmatched members meeting the conditions all have the same
cut block. There are at most $L$ pair prefixes and at most $2Q$
rows of cuts of unmatched members. Two cut times in the same row differ by $O_\eps(D)$. This follows from \eqref{eq:band} with equal
second coordinate, since the selected heights differ by at most $2D_2$. Row and time determine
the vertex. Hence by \eqref{eq:labels}, at fixed $X,x$,
\begin{equation}\label{eq:labelcount}
 \cN_{D_2}(\mathcal J_1)
 \le 2^{O_\eps(\LL)}\big(L+2Q\,O_\eps(D+1)\big)=2^{O_\eps(\LL)} .
\end{equation}
Here $\log L\le\log s=O(\LL)$ and $\log Q=O(\LL)$.
Here the knot vector is fixed.

\smallskip\noindent\emph{A forced violation.}
For a paired label let $r_0$ start the second half of $I_0$.
For an unmatched label set $r_0=y_z^*+1$. Designate the receiving side
in the initial order $\prec$ by
\begin{equation}\label{eq:rule}
\begin{array}{c|cc}
 \text{cut order}&r<r_0&r\ge r_0\\ \hline
 \lefts\rights&\text{right}&\text{left}\\
 \rights\lefts&\text{left}&\text{right}
\end{array}
\end{equation}
Consider any double success satisfying \eqref{eq:near} across opposite
sides of a paired label, or within an unmatched label. The exchanging
members need not be partners. We claim that the designated receiving
incidence violates its cut. For unmatched labels both paths visit
$M^*$, so this follows from Lemma \ref{lem:success} and \eqref{eq:rule}.

For paired labels we first show that no integer belongs to
$[r-h_b,r+h_b]\cap I_0$. If $a'$ belongs to it, let $z$ have its
cut in the half of $I_0$ opposite $a'$, and $y$ denote the other
member of the exchange. Use successful indices in both directions,
which give listed tests at both receivers by Lemma \ref{lem:local}.
If the receiving test at $z$ is in group $j$, then $a'\in S_j(z)$.
Its block therefore contributed this group's charge to the splitting
bit of the original pair of $z$. That bit is blank, so this group has charge less than $g$. Thus every listed
test of this group at $z$ has actual slack $>A_0/B_0$.

The test at $z$ uses $u=t_r(y)$ and the other uses $t_r(z)$. The
times differ by at most $b_1D<Q$, so their groups differ by at most
one. The test at $y$ is listed, so its group is occupied at $y$. Hence
those of the two knots $j,j+1$ used at $u$ that lie in $\mathcal K$ are marked
for the pair of $z$ and relevant for the pair of $y$. Their values agree by
the common word, and knots outside $\mathcal K$ are zero. Other knots of the two
pairs can differ. Hence
$\Psi_{x(z)}(u)=\Psi_{x(y)}(u)$. For the index $e$ at $z$,
\eqref{eq:testineq} gives, retaining the receiver sign,
\begin{equation}\label{eq:sign}
\begin{aligned}
 \tau_e-\alpha J_{V_z}(u)
 &\le 2D_2+\alpha\big(J_{V_y}(u)-J_{V_z}(u)\big)\\
 &\le 2D_2+\norm{Z_y^\circ-Z_z^\circ}
 \le 2D_2+10(N_0+1)R < A_0/B_0 ,
\end{aligned}
\end{equation}
by \eqref{eq:near} and \eqref{eq:room}. This contradicts the blank
bit. So no such $a'$ exists. We apply the estimate before \eqref{eq:marktime} to the realizing edge of the designated receiving mark. It shows that
the row of this mark differs from $r$ by at most $b_2D<h_b$. So the mark is strictly below both cut rows for $r<r_0$ and strictly above both for $r\ge r_0$.
This proves the violation in the paired case.

\smallskip\noindent\emph{Original parts for grouping.}
In piece $i$ partition the retained members by $c_i,\mathcal J_1$
and side. Use these as original parts. In a record class the selected
heights are within $A_0+D_2<D_1$ of the same $Z_i$ by \eqref{eq:pert}.
Hence at most $M2^{O_\eps(\LL)}=\HH^{o(1)}$ original labels
$\mathcal J$ occur there by \eqref{eq:assume} and \eqref{eq:labels}.
Here $x$ is not fixed, so \eqref{eq:labelcount} does not apply. Instead we
count all prefixes, blocks, cut vertices and sides. They add at most
$H^{O(1)}$ choices since $2^L<2H$. Thus each full record has $\HH^{o(1)}$
subdivisions. By \eqref{eq:assume}, \eqref{eq:loss}, the number
of prescriptions and \eqref{eq:blank}, the retained fraction of
$\Om_0\times\G^{\mathcal K}\times\Pi$ is at least $\HH^{-o(1)}$.

In each full class of $c_i$ on $\TO$ every $N_e$ for that piece has
density at most $\HH^{-2}$ by construction. For the primary rare sets apply \eqref{eq:restrict}, starting
from $\Om_0\times\G^{\mathcal K}\times\Pi$. For the $N_e$ use its proof,
starting from the full records on $\TO$. Adding the bounds, the mean largest
rare density over original parts weighted by size is at most
$\HH^{-4+o(1)}+\HH^{-2+o(1)}$. Consequently the proportion in bad
parts with threshold $\xi_0=\HH^{-1}$ in any piece is $o(1)$.

Within each paired label match the sides by the original pairing.
For an unmatched label take two copies of the list matched by identity.
Split each piece at $r_0$ if necessary into at most two ranges, with
the receiver in each case determined by \eqref{eq:rule}. The references
satisfy \eqref{eq:reference}. Indeed $\norm{Z_z^\circ-J_{V_z}}\le A_0$,
\eqref{eq:pert} gives the second condition, matched vectors $x$ agree
so their member references are within $2D_2$ by \eqref{eq:allow},
and \eqref{eq:room} gives the final condition.

\smallskip\noindent\emph{Incidences for the second grouping.}
For every double success across the lists of one label satisfying
\eqref{eq:near}, fix one successful index in the designated direction.
We do this now, before any receiving partitions are constructed.
By the violation argument these choices all violate their receivers'
cuts. In piece $i$ let $E(z)$ be the set of chosen indices received
at $z$ and $E^s(y)$ the set sent by $y$. On one side $Y$ of a label
and for senders on the other side we have
\begin{equation}\label{eq:inc2}
 |E^s(y)|\le m,\qquad
 \left|\left\{e\in\bigcup_{\substack{z'\in Y\\
                  \norm{Z_i(z')-Z_i(z)}\le4R}}E(z')
         \ \middle|\ z\in P_e\setminus N_e\right\}\right|\le m
 \quad(z\in Y).
\end{equation}
Indeed in the reverse direction $y$ is the receiver, so by Lemma
\ref{lem:local} it lists a test in the same row, and this row is in $\cR(y)$. In the second count the original label
$\mathcal J$ agrees, so membership in $P_e$ gives eligibility.
The neighborhood conclusion of that lemma puts every counted $e$
on the list of $z$. Both estimates now follow from \eqref{eq:local}.

Apply Lemma \ref{lem:group}(II) separately for each piece, label
and side to the union of the good original parts there, skipping
empty unions. Use the references $Z_i$, constant on original parts,
and the incidences $E(z)$ with $V_e=P_e$ restricted to this list.
Restrict $N_e$ and rare sets as well. Intersections of the order
intervals restrict to intersections in the induced orders, and the
second bound of \eqref{eq:inc2} gives \eqref{eq:inc} after restriction.
The row orders agree on levels $k_r$ by \eqref{eq:sweep}. In a
$Z_i$-ball of radius $R$ selected heights have diameter at most
$2A_0+2D_2+2R\le3D$, so by \eqref{eq:band} there are at most
$\lfloor b_1D\rfloor+1\le m$ levels at any row. Set
$b_*=\lfloor\HH^{1/3}\rfloor$, which dominates every fixed power
of $m=\HH^{o(1)}$. A member lies in at most $H^{O_\eps(1)}$ rare
sets, since it lies in one point fiber, in no more than one cell for each ordinary index, and, by disjointness, in no
more than one $N_e$ for each choice of $\sigma,r,k,j,T$.
Fix a member, possibly outside a good original part $c$. Each rare set
containing it has density at most $\xi_0$ in $c$. So the number of members of
$c$ that share some rare set with it is at most
$H^{O_\eps(1)}\xi_0|c|\le |c|/b_*^2$. All hypotheses hold.

At each retained member choose one unaccepted incidence if one is
available in a piece where it is outside the local-count exceptions.
Call the family of such choices $\cA$. For the duplicated lists of unmatched
labels count
an underlying member only once, choosing from either role if necessary.
In $\cB(\cA)$ the vector $x$ is fixed. So for fixed $X,x$ we can subtract
$\Psi_x$ from the center of a $D_2$-ball
of selected heights. By \eqref{eq:pert} this puts the members in a
$Z_i$-ball of radius $2D_2=R/15$. There are $2^{O_\eps(\LL)}$ labels
by \eqref{eq:labelcount}, at most $m^{O(1)}$ unaccepted indices
per label, side and piece outside the specified exceptions, and
$(D+2)^{O_\eps(1)}$ fixed receiving bounds per index. Therefore
$\cB(\cA)\le2^{O_\eps(\LL)}$. All the chosen incidences are violations,
so the assumed failure of the lemma gives, also for the empty family,
\begin{equation}\label{eq:rejected}
 |\cA|/|\TO|\le2^{O_\eps(\LL)}/F .
\end{equation}
Since we retained at least $2^{-O_\eps(\LL)}|\TO|/5$ members, this
costs at most $2^{O_\eps(\LL)-\Lambda\LL}=o(1)$ of them.

\smallskip\noindent\emph{Contradiction from a product.}
Exempt those just chosen, the exceptions of both grouping conclusions,
and members in bad original parts in any piece. For duplicated lists
exempt a member in both roles if either requires exemption. Uniformity
in Lemma \ref{lem:group} permits summing its bounds by list size,
with at most three pieces and at most a factor two from duplication.
The total exceptional fraction is $o(1)$. Extend the three numbered
partitions by the bad original parts, on which the reference is
constant. Give exceptions arbitrary interval divisions. Since the
sides have equal size, averaging the sum of their exceptional fractions
with weights proportional to size gives a label with exceptional
fraction $o(1)$ on each side.

Use original sending parts and the numbered receiving partitions
for this label in Lemma \ref{lem:walk}. Intersect each receiver's
three intervals in a piece with each range, preserving the numbers
even for empty intersections. There are boundedly many partitions
and ranges. The receiving parts at nonexceptional members have
rare densities at most $1/b_*\le\xi_0^{1/4}$, and the sending parts
are good. The argument following \eqref{eq:near} gives a product
with a fraction bounded away from zero of nonexceptional double
successes in the specified interval and case satisfying \eqref{eq:near}.
All these pairs have designated choices. Every incidence so received
is accepted, since otherwise the receiver would have been exempted.

For a fixed sender in this product at most $m$ indices are used by these double
successes, by \eqref{eq:inc2}. Each used index $e$ has a nonexceptional
receiver in this very numbered part with its row in the indicated
interval. Thus Lemma \ref{lem:group} bounds the density of $P_e$
in the entire receiving part by $m^{-5}$. Every receiver using $e$
lies in $P_e$. Sum over the indices and average over senders. The
product fraction is at most $m\,m^{-5}=o(1)$, a contradiction.
\end{proof}

\begin{proof}[Completion of Proposition \ref{prop:reduction}
after \HSSauthors, \S9]
Lemma \ref{lem:small} gives $W>W_0$. Take an inclusion-maximal
family of incidences satisfying \eqref{eq:price}. This exists since
the empty family qualifies and the list is finite. For either cut
order fewer than $|\TO|/5$ members under consideration admit a cut
satisfied by every chosen incidence there. Otherwise prescribe such
a cut at each of them. Lemma \ref{lem:cut} supplies a nonempty
qualifying family of violations, disjoint from the chosen family.
The union of the two families would satisfy \eqref{eq:price} as well, which is impossible for a maximal family. So there are at least $(9/10-2/5)|\TO|=|\TO|/2$ members at which
neither order admits such a cut. At each, opposite marks at the same time already give an
alternating triple by using one twice. Otherwise list the marks by
increasing time. If the sides changed at most once, a separating
cut would exist in one of the orders, including when only one side
occurs, since all marks are interior. Thus each of these members has
an alternating triple. The maximal family has size at most $m|\TO|$
by \eqref{eq:local}, so its local count at fixed $X,x$ is at most
$mF\le F^2$ by $\log m=O(\LL)$.

Fix a single vector $x$ for which at least half of $\Om\times\Pi$
have such triples, by averaging. Now drop $\varpi$. Each copy in $\Om$ is represented at
most $|\Pi|$ times, hence at least half of $\Om$ are represented.
Choose one triple per represented copy. Its bounds are $d$-tight
by Lemma \ref{lem:listed}. By \eqref{eq:loss} at least $|I|/4$ copies
remain, and the local count holds across all orders $\varpi$ since
only $X,x$ had to be fixed. This proves the proposition.
\end{proof}

\section{Iteration}\label{sec:iteration}
\begin{proof}[Proof of Theorem \ref{th:main}, using the iteration of
\HSSauthors, \S10]
Work along \eqref{eq:contra} with the scale and list of
Proposition \ref{prop:reduction}. Start at $W=L$, $I=\Om_0$,
$X=P$ everywhere. Then $M=1$ and $E(P)\le h-2<D$ by
\eqref{eq:crude} and \eqref{eq:scales}. Whenever \eqref{eq:assume}
holds with $W>W_0$, keep the copies receiving triples. Group them
globally, not ball by ball, by old assigned set and ordered triple. Give all
copies of a group the set $Y$ of its underlying points. Each point of $Y$ has a
selection in that group at which the triple is $d$-tight with error $b$, so Lemma \ref{lem:tight} gives
\begin{equation}\label{eq:step}
 E(Y)\le s+4d<D_1 .
\end{equation}
In a $D_2$-ball there were at most $M$ old sets since $D_2<D_1$.
Per old set there are at most $F^6$ triples there. Each such choice
specifies a single new set even if some of its points are represented
only outside the ball. Replacing $W$ by $3W/4$ takes $(D,D_1)$ to
$(D_1,D_2)$ exactly. The second left side in \eqref{eq:assume} thus
increases by a factor at most $4F^6$, including the loss of copies.

For any prefix of the steps through the first value at most $W_0$,
sum $W$ and $W^{-1/4}$ over the values from which a step was made. All of them
exceed $W_0$, since the value reached last is not included. Both sums are
geometric. The first sum is at most $4L$ and the second at
most $W_0^{-1/4}/(1-(3/4)^{1/4})$. Thus the logarithm of the total
factor is at most
\begin{equation}\label{eq:iteration}
 \sum_{W}(2+6\Lambda\LL)
 =O(\Lambda L+\Lambda s/W_0^{1/4})
 =O(s/K_0+s/\Lambda^3)
 =o\big((\log\HH)/\sqrt\Lambda\big).
\end{equation}
Consequently \eqref{eq:assume} is preserved through that first value
at most $W_0$, still strictly larger than $3W_0/4$. The proposition
then forces $W>W_0$, a contradiction. Each step used a uniform
deterministic implication, with no need to sum vanishing exceptional
fractions over the iteration. This rules out \eqref{eq:contra} for
arbitrarily large $\Lambda$ and proves \eqref{eq:main}. The reversal
of slopes described in Section \ref{sec:geometry} proves the
interchanged assertion.
\end{proof}

\section{Proofs of the consequences}\label{sec:threshold}

\begin{proof}[Proof of Corollary \ref{cor:general}]
Let $P$ be a nonempty generalized configuration without $n$ convexly independent
points. It is given by a simple allowable half-period. For at least three points this
is Lemma \ref{lem:order}, and for one or two points it is clear. Theorem \ref{th:main} with $h=n-1$ and $p=1/2$, without a
condition on caps, gives $|P|\le2^{n-1}(n+1)^{C}$. So
$g(n)\le2^{n+O(\log n)}$. The equality $b(n)=g(n)$ is
\cite[Theorem 1.1]{DHH}. It is an equality of numbers. We make no statement
about caps, cups or individual subfamilies of a family of bodies.
\end{proof}

For the other consequences we need the construction of Erd\H{o}s and
Szekeres \cite{ES35} and one of its properties.

\begin{lemma}\label{lem:construction}
For all integers $i,j\ge0$ there is a set of $\binom{i+j}i$ points in the
plane in general position, with distinct $x$-coordinates, in which every cap
has at most $i$ edges, every cup has at most $j$ edges, and every subset in
convex position has at most $\max(i+j,1)$ points.
\end{lemma}
\begin{proof}
If $i=0$ or $j=0$, take one point. Otherwise place a set for $(i,j-1)$ to
the left of a set for $(i-1,j)$, and move the right set upwards until every
line through a point of each set has a larger slope than all lines inside
the two sets. No three points are on a line. A cap that meets both sets has
no edge inside the left set, since this edge would be followed by a larger
slope. So it has at most $1+(i-1)$ edges. In the same way a cup that meets
both sets has no edge inside the right set and has at most $(j-1)+1$ edges.
By Pascal's identity the union has $\binom{i+j}i$ points.

Let $Q$ be a subset in convex position with at least three points. The
boundary of its convex hull consists of a cap and a cup from the leftmost to
the rightmost point of $Q$. The number of points of $Q$ is the sum of the
numbers of edges of these two chains, so it is at most $i+j$. If $i,j\ge1$,
two points are also at most $i+j$ points.
\end{proof}

\begin{corollary}\label{cor:sharp}
Let $0<\eps\le1/2$. For all $\eps\le p\le1/2$ and all integers
$h\ge2/\eps$ there is a set $P$ of points in the plane that satisfies the
conditions of Theorem \ref{th:main} and has
\[
 \log |P|\ge H_2(p)\,h-\log(h+1)-O_\eps(1).
\]
\end{corollary}
\begin{proof}
Take the set of Lemma \ref{lem:construction} with $i=\lfloor ph\rfloor$ and
$j=h-i$. For integers $0<k<l$ we have
\begin{equation}\label{eq:type}
 \frac{2^{lH_2(k/l)}}{l+1}\le\binom{l}{k}\le2^{lH_2(k/l)},
\end{equation}
since $\binom lk2^{-lH_2(k/l)}$ is the probability of the value $k$ for the
binomial distribution with parameters $l$ and $k/l$, and $k$ is its most
likely value. The derivative of $H_2$ is bounded on $[\eps/2,1/2]$, and
this interval contains $i/h$ and $p$. So $hH_2(i/h)\ge hH_2(p)-O_\eps(1)$.
\end{proof}

Let $N_{\rm gen}(n,a,u)$ be defined like $N(n,a,u)$, for generalized
configurations given by a simple allowable half-period. Then
$N(n,a,u)\le N_{\rm gen}(n,a,u)$.

\begin{proof}[Proof of Theorem \ref{th:etv}]
\emph{The lower bound.} This is proved in \cite{ETV}. Here is a short argument.
For $n-u\le i\le a-2$ let $X_i$ be the set of Lemma \ref{lem:construction} for
the pair $(i,n-2-i)$. It has $\binom{n-2}i$ points. Apply the map
$(x,y)\mapsto(\delta x,\delta^2y)$ with a small $\delta>0$ to $X_i$ and translate it
to the point $(i,i^2-2ni)$. If $\delta$ is small enough, the lines inside a set
have slopes close to $0$, and the lines that join $X_i$ and $X_j$ have slopes
close to $i+j-2n<-1$. So two points of one set and a point of a later set form a
cap. One point and two points of a later set form a cup, and so do points of
three different sets. The union of all $X_i$ is in general position.

A cap that meets more than one set has only one point outside its first set
$X_i$, and $i\le a-3$. So it has at most $(i+1)+1\le a-1$ points. A cup that
meets more than one set has at most one point in each set before the last one that
it meets, say $X_j$. So it has at most $(j-n+u)+(n-1-j)=u-1$ points. Caps in $X_i$ have at most
$i+1\le a-1$ points and cups at most $n-1-i\le u-1$. Now let $Q$ be a subset in
convex position that meets more than one set, and let $X_i$ be the first and $X_j$
the last one. Three points of $X_i$ in $Q$ form a cap, since otherwise the middle
one lies in the triangle formed by the other two and a point of $Q\cap X_j$. In
the same way $Q\cap X_j$ is a cup. A set between them contains at most one point
of $Q$, since for two such points one of them lies in a triangle formed by the
other one, a point of $Q\cap X_i$ and a point of $Q\cap X_j$. Hence $|Q|\le(i+1)+(j-i-1)+(n-1-j)=n-1$.
A subset of a single $X_i$ in convex position has at most $n-2$ points.

\emph{The upper bound.} We prove it for $N_{\rm gen}(n,a,u)$. Put
\[
 h=n-1,\qquad r=a-2,\qquad s=u-2 .
\]
Then $1\le r,s\le h-1$ and $r+s\ge h-1$. Let $P$ be a nonempty configuration as in
the definition of $N_{\rm gen}(n,a,u)$. All its convexly independent
subsets have at most $h$ points, its caps have at most $r$ edges and its cups
at most $s$ edges.

Suppose first that $r+s\le h$. By \eqref{eq:crude} and since binomial
coefficients increase with both lengths, $|P|\le\binom{r+s}r$. If
$r+s=h-1=n-2$, this is the only term $\binom{n-2}{a-2}$ of the sum. If
$r+s=h$, it is $\binom{n-1}{a-2}=\binom{n-2}{a-3}+\binom{n-2}{a-2}$, which is
again the whole sum. So here the theorem holds with equality.

Now let $r+s>h$ and put $k=\min(r,s,\lfloor h/2\rfloor)$. We claim that
\begin{equation}\label{eq:etvupper}
 |P|\le n^{O_\eps(1)}\binom hk .
\end{equation}
If $n\le8/\eps$, this follows from the case $p=1/2$ of Theorem
\ref{th:main} without a condition on caps, because $|P|$ is then bounded
in terms of $\eps$. Let $n>8/\eps$. If $\min(r,s)\ge\lfloor h/2\rfloor$, the
same case gives $|P|\le2^h(h+2)^{O(1)}$, and
$\binom h{\lfloor h/2\rfloor}\ge2^h/(h+1)$. Otherwise $k=\min(r,s)<h/2$ and
$k\ge\eps n-2\ge\eps h/2$. After exchanging caps and cups if necessary,
Theorem \ref{th:main} with $p=k/h$ and with $\eps/2$ in place of $\eps$ gives
$\log|P|\le hH_2(k/h)+O_\eps(\log n)$, and \eqref{eq:etvupper} follows from
\eqref{eq:type}.

Since $k\le h/2$, we have
$\binom hk=\frac h{h-k}\binom{h-1}k\le2\binom{n-2}k$. It remains to show
that $k$ or $n-2-k$ lies in the interval $[n-u,a-2]=[h-1-s,r]$, so that
$\binom{n-2}k=\binom{n-2}{n-2-k}$ is a term of the sum. If $k=r$, then
$k>h-s$. If $k=s$, then $h-1-k=h-1-s<r$. If $k=\lfloor h/2\rfloor\le r,s$,
then $h-1-k\le k\le r$ and $h-1-k\ge h-1-s$.
\end{proof}

\section*{Contributions and use of AI}

The mathematics and the text were produced by AI agents run by the authors.
The work was done on 26 December 2026 and grew out of a joint project on
convex heptagons, in which several people ran agents that shared their notes.
Wilhelm Klopp's agents (Claude Opus 5.6) found the paper \cite{HSS} for the
project and compared its coding of points with other codings. Dave Askey's
agent (GPT-6 Codex) identified sets with short caps as cases of the
Erd\H{o}s--Tuza--Valtr conjecture and studied small cases. Mack Grenfell's
agents did the rest. GPT-6.3 Astra found the extension to generalized
configurations and the weighted argument and wrote the proof. Claude Opus
5.6 directed this work and edited the paper.

Further runs of GPT-6.3 Astra, the model that wrote the proof, were asked to refute the results. They derived the
steps of the proof again and found missing conditions and unclear or wrong sentences
in earlier versions of the text, which we corrected, but no gap in the argument. These runs are not independent checks. One run of Claude Opus 5.6 checked
the references and the definitions. Another one, which had not seen the work before, read the whole proof line by line in the
version before the last changes of wording, with special attention to the accumulated losses, and found no mathematical error. Two programs, written independently of each
other, test finite statements in Sections \ref{sec:geometry} to
\ref{sec:exchange}, Lemma \ref{lem:margin}, Lemma \ref{lem:construction} and
the last step of the proof of Theorem \ref{th:etv} on small configurations, among
them one with nine points that cannot be realized by points in the plane. They check
finite instances and say nothing about the uniform estimates. The programs are at
\url{https://github.com/macklpgr/short-caps}.

No person has checked the proof, no part of it has been formalized, and the
paper has not been peer reviewed. The proof depends on the ideas of Hu, Shao and Shen \cite{HSS}. They state that they had developed the geometric reduction and the adaptive selection of
paths in \cite{HSS1}, that sweeps, complementary bounds and alternating marks were ideas from discussions among
the three of them since 2025, which they gave to ChatGPT as hints, that a draft of the proof came out of
extensive interactions with ChatGPT 6.3 Astra, and that they then verified the proof independently and rewrote the
draft. We have not been in contact with them.

\end{document}